\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{graphicx,amsthm,enumitem,booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[affil-it]{authblk}
\usepackage[bottom]{footmisc}
\usepackage{needspace}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Sharp species thresholds for the Spaak--Schreiber conjecture on permanence},
  pdfauthor={Zhenyu Sun},bookmarksnumbered=true}
\definecolor{ink}{HTML}{172D42}
\definecolor{teal}{HTML}{25556C}
\definecolor{rust}{HTML}{8A3928}
\definecolor{pale}{HTML}{F1F6F8}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\lead}[1]{\par\addvspace{1.4ex}\needspace{3\baselineskip}\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Del}{\Delta}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\glabel}[1]{G_{\le #1}}
\newcommand{\gproper}[1]{G_{< #1}}
\title{Sharp species thresholds for the\\
  Spaak--Schreiber conjecture on permanence}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Spaak and Schreiber conjectured that permanence follows if each
strongly connected component of the invasion graph admits positive
weights for which the weighted sum of invasion rates is positive
at every ergodic measure in that component. For autonomous population equations
without auxiliary variables, we show that the smallest counterexample
has four species, even with rational polynomial rates. For
Lotka--Volterra equations the minimum is five, even under strict
competition.

An orbit in the relative interior of a face can have its backward
limit set on a boundary cycle even when no vertex admits all the
missing species. We give a criterion on faces that recovers the
order needed for permanence. We also construct two five-species polynomial systems
with the same boundary invariant probabilities and the same
invasion rates at every such probability. Both pass the componentwise
test. In one, the fifth species dies out exponentially on an open
set. In the other, all species persist uniformly.

For one competition matrix, with intrinsic growth rates fixed,
the nearby nonpermanent systems form a smooth hypersurface.
At a second matrix nonpermanence persists under independent
perturbations of all coefficients.
\end{abstract}

{\linespread{.965}\selectfont\tableofcontents\par}
\clearpage

\section{Introduction}\label{intro}

Consider three species in cyclic competition. At each single-species
equilibrium the other two species have growth rates $1$ and $-1/2$
in a common time scale. In cyclic order the three growth vectors are
\[
 (0,1,-1/2),\qquad (-1/2,0,1),\qquad (1,-1/2,0).
\]
Each vector has a negative entry. Their mean is
$(1/6,1/6,1/6)$. Thus no vertex admits the simultaneous invasion
of both missing species. Averaging the rates in nearly equal
proportions nevertheless gives positive growth in all three
coordinates. In the system of \sect{ex} a complete orbit in the
open triangle has its backward limit set on the boundary and
converges to the center in forward time. The full invasion graph
has no path from any of the three vertices to the center.

This distinction matters for a familiar test of permanence. In a
population model with per capita growth rates $f_i$, the product
$P_w(X)=\prod_i X_i^{w_i}$ with $w_i>0$ satisfies
\[
 \frac{\mathrm d}{\mathrm dt}\log P_w(X(t))
       =\sum_i w_i f_i(X(t)).
\]
A strictly positive mean for every invariant probability on the
extinction boundary makes $P_w$ increase over a fixed time interval
near that boundary. This gives a criterion for coexistence
\cite{Hof,Hut}. With a Morse decomposition of the boundary one
may choose a different vector $w$ on each successive invariant
set \cite{Sch,PS}. The order of these sets is essential. An orbit
returning to the same set may undo the gain in one product while
another product is increasing.

Hofbauer and Schreiber \cite{HS} showed how to recover such an order
from an acyclic invasion graph. For graphs with cycles, Spaak and
Schreiber \cite[Appendix~B, p.~1856]{SS} proposed grouping communities
that are mutually reachable and testing a common weight vector
within each group. Contracting these groups always gives an acyclic graph.
We determine the smallest number of species for which a boundary
orbit can defeat this test. We then examine how much information is
lost in passing from the flow to the graph. Even retaining every
boundary invariant probability and every numerical invasion rate
can leave permanence undecided.

\subsection{The componentwise test}\label{question}

Let $[n]=\{1,\ldots,n\}$ and $\R_+=[0,\infty)$. We consider
\begin{equation}\label{sys}
 \dot X_i=X_i f_i(X),\qquad X\in\R_+^n,\quad i\in[n].
\end{equation}
There are no auxiliary variables. We assume that the rates are
continuous, the vector field is locally Lipschitz, and the global
forward semiflow $\phi$ has a compact invariant global attractor
$\Gamma$ attracting bounded sets. Write $X\gg0$ if all coordinates
are positive. The system is \emph{permanent} if some $\eta>0$
satisfies
\[
 \liminf_{t\to\infty}\min_{i\in[n]} X_i(t)\ge\eta
 \qquad\text{for every } X(0)\gg0.
\]
Thus every positive orbit eventually stays above $\eta/2$ in each
coordinate, with an entry time that may depend on the initial state.

Put $\Gamma_0=\Gamma\cap\{\prod_i X_i=0\}$. For an invariant
probability $\mu$ on $\Gamma_0$ set $r_i(\mu)=\int f_i\dd\mu$.
If $\mu$ is ergodic, the population support
$\{i:X_i>0\}$ is almost surely constant, since the coordinate strata
are invariant. We call its value $S(\mu)$ the \emph{resident set}
or \emph{label} of $\mu$. At a recurrent generic point and along
return times $t_k\to\infty$, each resident $i$ satisfies
\begin{equation}\label{resident}
 r_i(\mu)=\lim_{k\to\infty}
 \frac{\log X_i(t_k)-\log X_i(0)}{t_k}=0
\end{equation}
by the ergodic theorem. This argument requires no integrability
assumption on $\log X_i$.

For every missing species $i\notin S(\mu)$ we assume that $r_i(\mu)$
is nonzero and that its sign depends only on $S(\mu)$. The notation
$r_i(S)>0$ or $r_i(S)<0$ specifies this common sign. Magnitudes
may depend on the measure. The vertices of the invasion graph $G$
are the realized proper labels. We write $O=\varnothing$ for the
origin's label and abbreviate $\{1,2,4\}$ to $124$, and similarly
for other single-digit indices. For distinct labels the edge rule
of \cite{HS} is
\begin{equation}\label{edge}
 S\longrightarrow T\quad\Longleftrightarrow\quad
 \begin{cases}
 r_j(S)>0 &\text{for every }j\in T\setminus S,\\
 r_i(T)<0 &\text{for every }i\in S\setminus T .
 \end{cases}
\end{equation}
The first line tests the species gained in the transition, the
second those lost. In particular opposite edges are impossible.

A strongly connected component (SCC) is a maximal set of mutually
reachable vertices. Singletons are included. An SCC is \emph{terminal} if no edge
leaves it for a different SCC. The proposed test is
\begin{equation*}\tag{CW}\label{CW}
 \begin{gathered}
  \text{For each SCC }C\text{ there exists } w^C\gg0\text{ such that}\\
  w^C\cdot r(\mu)>0
  \quad\text{for every boundary ergodic }\mu\text{ with } S(\mu)\in C .
 \end{gathered}
\end{equation*}
This uses the mutual reachability formulation of
\cite[Appendix~B]{SS}. A vector working on an SCC also works on
each directed cycle in it. All our counterexamples thus pass the
individual cycle tests as well.

\subsection{Species thresholds and boundary dynamics}

\begin{theorem}[Species thresholds]\label{main}
Under the standing hypotheses, \eqref{CW} implies permanence for
$n\le3$. For every $n\ge4$ there is a nonpermanent system satisfying
\eqref{CW} whose rates are polynomials with rational coefficients.

For Lotka--Volterra rates
\begin{equation}\label{LV}
 f(X)=b-BX
\end{equation}
the implication holds for $n\le4$. For each $n\ge5$ it fails for
some rational matrix $B$ with $B_{ij}>0$ for all $i,j$,
$B_{ii}=2$ and $b=\one$, the column of ones.
\end{theorem}

The difference between the two thresholds already appears on
two-species faces. In a dissipative scalar Lotka--Volterra equation,
a negative intrinsic rate precludes a positive equilibrium. A nonlinear equation can have both. The
origin can then take the place of one vertex of a competitive
triangle, leaving two more coordinates in dimension four to drive
a return. Sections~\ref{faces} and \ref{low} prove the lower bounds. In both proofs we use the fact that a boundary community missing
only one species must, by \eqref{CW}, admit \emph{every} positive
weight vector.

\begin{theorem}[Approach to the boundary]\label{osc}
For each of the systems \eqref{mat} and \eqref{four},
there is a nonempty open set of positive initial conditions on which
\begin{equation}\label{oscillate}
 \lim_{t\to\infty}\min_i X_i(t)=0,\qquad
 \liminf_{t\to\infty}X_i(t)=0<\limsup_{t\to\infty}X_i(t)
 \quad\text{for every }i .
\end{equation}
\end{theorem}

In \eqref{oscillate} the identity of the smallest population changes
repeatedly. To obtain extinction of a fixed species we construct a
return along which its cumulative loss dominates all its gains.
A change in the fourth equation breaks this return while preserving
the growth rates on the recurrent part of the boundary.

For a rate vector $f$ write
\[
 \mathfrak D(f)=\{(\mu,r(\mu)):\mu\text{ is an invariant probability
 on the extinction boundary}\}.
\]
Here $\mu$ is a measure on the population space, and we include all invariant mixtures.

\begin{theorem}[Identical boundary data]\label{paired}
There are two five-species systems $\mathcal S_+$ and $\mathcal S_-$
with rational polynomial rates $f^+$ and $f^-$ differing only in
$f_4$. Both satisfy \eqref{CW}, and
$\mathfrak D(f^+)=\mathfrak D(f^-)$. For $\mathcal S_+$,
\[
 0<X_5(t)\le C(X(0))e^{-t/2}
\]
on a nonempty open set of positive initial conditions.
The system $\mathcal S_-$ is permanent.
\end{theorem}

The systems in \sect{poly} agree pointwise on the supports
of all boundary invariant probabilities, including a periodic
orbit. They differ along a passage between these supports.
In $\mathcal S_+$ a single isolated chain component of $\Gamma_0$
carries measures from both terminal SCCs. In $\mathcal S_-$ the
order of the boundary orbits with $X_1+X_2+X_3=1$ allows us to
use the weights separately.
A related distinction between graphs and chain components occurs
for response graphs in games \cite{BS}. For those graphs Yuan and
Sun study mergers of sink equilibria \cite{YS1} and conditions for
quantitative attraction \cite{YS2}.

For affine rates with $n\ge2$ and $b\gg0$, the numerical
rates at the origin and on the axes determine the dynamics up to
a change of population units, as we show in \sect{bary}.
Keeping only the graph allows much more freedom.

\begin{theorem}[Dependence on the coefficients]\label{rmain}
For strictly competitive Lotka--Volterra systems the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Near the five-species matrix \eqref{mat}, with $b=\one$ fixed,
the invasion graph and the weights witnessing \eqref{CW} can be
kept fixed. The nonpermanent systems form a smooth hypersurface
transverse to the $B_{42}$ direction.
\item For every $n\ge5$ there is an open set of pairs $(b,B)$
satisfying \eqref{CW} for which $\min_i X_i(t)\to0$ on a common
nonempty open set of positive initial conditions. The center can
be chosen rational with $b_i=1$ and $B_{ii}=2$ for every $i$.
\end{enumerate}
\end{theorem}

The first system allows a direct comparison of graph and flow.
Write $z$ for the frequency of species five. In one circuit, at
successive crossings of a section near a two-species saddle,
\[
 \frac{\log z_{\rm next}}{\log z}\longrightarrow\frac{409}{100}.
\]
Here $z\to0$ in a narrowing neighborhood of a connection.
Section~\ref{tube} proves that the return lands inside that
neighborhood again. Section~\ref{sensitivity} shows that splitting
the connection in either direction restores permanence.
The open family in \sect{openrob} replaces the saddle by an axis
equilibrium. A strict inequality between growth rates then determines
the exit even when the intrinsic rates vary independently.

Sections~\ref{lift} and \ref{polythreshold} address two restrictions
on the constructions, strict competition in higher dimension and
polynomial rates in dimension four. Section~\ref{consequences}
computes occupation times for the competitive and polynomial
examples. In the extinction example the subsequential limits
of $t^{-1}\log X_5(t)$ fill the interval $[-2,-3/2]$. Appendix~\ref{six} gives an
affine example where delayed recovery of total density controls the
return. Appendix~\ref{checks} collects the finite calculations.
Throughout, terminating decimals denote exact numbers, and variables
used in an individual construction are local to it.

\section{A permanence criterion on coordinate faces}\label{faces}

The weight for a graph component can be used as soon as we know
which invariant measures an orbit may encounter before it moves
to a later component. We first give the condition on faces that
will supply this order. We then construct the required invariant
sets, starting on the axes and adding one open stratum at a time.

For $I\subsetneq[n]$ let
\[
 F_I=\Gamma\cap\{X_j=0\text{ for }j\notin I\},\qquad
 Y_I=\bigcup_{J\subsetneq I}F_J,\qquad F_I^\circ=F_I\setminus Y_I .
\]
We call $Y_I$ the boundary of $F_I$ and $F_I^\circ$ its open
stratum. These terms refer to coordinates, even when $\Gamma$ has
empty interior. Write $\gproper I$ and $\glabel I$ for the graphs
induced by the labels strictly contained in $I$ and contained in
$I$, respectively. For $S\subsetneq I$ a realized label, call
$S$ \emph{positive in $I$} if $r_i(S)>0$ for every $i\in I\setminus S$,
and \emph{negative in $I$} if all these signs are negative.
By \eqref{edge} every positive label points to every negative
label in $\gproper I$. We say that one component reaches another
if a directed path goes from the first to the second.

\begin{theorem}[Ordering on faces]\label{facecriterion}
Assume \eqref{CW}. For each nonempty proper $I\subsetneq[n]$ suppose
that $\gproper I$ is acyclic or has exactly one nonsingleton SCC.
In the latter case require that this component $C$ satisfy both
of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In $\gproper I$ every positive label outside $C$ reaches $C$,
and $C$ reaches every negative label outside $C$.
\item If $|I|\le n-2$ and $I$ is realized, then $I$ and $C$ belong
to the same SCC of $\glabel I$.
\end{enumerate}
Then \eqref{sys} is permanent.
\end{theorem}

For instance, both requirements hold if $C$ contains a positive
label $S_+$ and a negative label $S_-$. The direct edges just
described give (i), and if $I$ is realized then
$S_+\to I\to S_-$ gives (ii). They also hold if $\glabel I$ is
strongly connected. Indeed, a path segment
\begin{equation}\label{shortcut}
 S\longrightarrow I\longrightarrow T
\end{equation}
can always be replaced by $S\to T$, since $S$ is positive and
$T$ negative in $I$. In particular $S\ne T$. Adjoining $I$ never
merges distinct SCCs of $\gproper I$. The same argument applies
to the formal addition of a full vertex $[n]$ to $G$, using only
the signs at its neighbors.

The omission of (ii) in codimension one will account for the
four-species Lotka--Volterra bound. In that case we can assign
a measure of label $I$ to the block of $C$ even when their
vertices have no path between them.

\subsection{Weights on invariant sets}

Uniqueness and invariance give a flow on $\Gamma$. On a compact
invariant set, a \emph{Morse decomposition} is a finite ordered
family of disjoint nonempty compact invariant sets, called blocks,
such that each point outside them has its $\alpha$-limit in one
block and its $\omega$-limit in a strictly later block
\cite{Conley}. A connection from one block to another means an
orbit with these past and future limits. Each block is isolated
in the decomposed set. In fact, a complete orbit confined to a
closed neighborhood of the block disjoint from the others can
only have both limits there, and hence lies in the block.
Recurrence implies that every ergodic probability is concentrated
on one block.

Let $K_+$ be the closure of the union of the $\omega$-limit sets
of all positive orbits. It is a compact invariant subset of $\Gamma$.
A Morse decomposition of $\Gamma_0$ will suffice for the next
lemma. We state the weaker order condition used in \sect{poly}.

\begin{lemma}[Weighted repulsion]\label{repel}
Let $Y\subset\Gamma_0$ be compact and invariant with
$K_+\cap\Gamma_0\subset Y$. Suppose $Y$ contains finitely many
ordered, pairwise disjoint, nonempty compact invariant blocks.
For each point of $Y$ outside them, suppose its $\omega$-limit
lies in a block and its $\alpha$-limit meets a strictly earlier
block. If for each block $M$ some $w\gg0$ satisfies
$w\cdot r(\mu)>0$ for every ergodic probability on $M$, then
\eqref{sys} is permanent.
\end{lemma}
\begin{proof}
Fix $M$ and put $g=w\cdot f$. Ergodic decomposition gives
$\int g\dd\mu>0$ for every invariant probability on $M$. By weak
compactness the minimum is some $m>0$. For all sufficiently large
$T$ we have
\[
 \frac1T\int_0^T g(\phi_t q)\dd t\ge m/2\qquad(q\in M),
\]
since otherwise a weak limit of empirical probabilities on intervals
of diverging length would contradict the minimum. This gives the
finite-time condition in \cite[Theorem~3.2 of the preprint]{PS}.
We include the argument that makes the resulting bound uniform
over positive orbits.

Failure of permanence would give $K_+\cap\Gamma_0\ne\varnothing$,
since each orbit is eventually bounded and its coordinate minimum
attains its limiting infimum on its limit set. This intersection is
invariant and lies in $Y$. By the
forward limit condition it meets a block. Take the earliest such
$M$. Fix $T$ as above
and a compact neighborhood $N$ of $M$ in the orthant avoiding
the other blocks, small enough that the average is at least $m/4$
on $N$. Write $\partial N$ for the boundary relative to $\R_+^n$.
It is compact and has positive distance from $M$. No positive
orbit can stay in $N$ forever, since iteration in steps of $T$
would make $\log P_w$ unbounded above.

For each large $k$ choose a positive orbit whose limit set comes
within $1/(2k)$ of $M$. It visits the $1/k$-neighborhood of $M$
arbitrarily late, with intervening exits from $N$. Choose an exit
after which the orbit remains within $1/k$ of its own limit set,
and a subsequent visit. The time from the last crossing of
$\partial N$ before this visit to the visit tends to infinity as
$k\to\infty$. Otherwise a limit point of the crossings would
reach $M$ in bounded time, contrary to backward uniqueness.
Thus a subsequence of crossings converges to a point
$q\in K_+\cap\partial N$ whose forward orbit stays in $N$.
It cannot be positive and therefore lies in $Y$. Its future
limit must be in $M$, so its past limit meets an earlier block in $K_+$.
This contradicts the choice of $M$.
\end{proof}

\subsection{Limits of orbits crossing a face}

If a bounded complete orbit has $X_i>0$, its forward and backward
empirical limits $\nu^+,\nu^-$ satisfy
\begin{equation}\label{pass}
 \int f_i\dd\nu^+\le0,\qquad \int f_i\dd\nu^-\ge0 .
\end{equation}
Indeed, integrate the logarithmic equation on $[0,T]$ and
$[-T,0]$, respectively, and use the upper bound on $X_i$.
Call a block \emph{of single support $S$} if it lies in $F_S^\circ$.
For every missing coordinate the strict sign at $S$ holds for all
invariant measures on such a block by ergodic decomposition.
Consequently a connection between blocks of different single
supports gives the corresponding edge by \eqref{pass}. In
particular, for an orbit in $F_I^\circ$ a single-support limit
block on $Y_I$ must be positive in $I$ at the past end and negative
in $I$ at the future end.

Two compactness facts will allow us to use these signs even before
we know that a limit set lies in one block.

\lead{Isolation in the larger face}
A single-support Morse block $M$ on $Y_I$ is isolated in $F_I$.
Otherwise complete orbits outside $M$ stay in arbitrarily small
neighborhoods of $M$. Isolation in $Y_I$ puts these orbits in
$F_I^\circ$ for small enough neighborhoods. Fix $i\in I\setminus S$
and pass to subsequential limits of their forward and backward
empirical measures. Both limiting measures are supported on $M$,
contradicting the common strict sign and \eqref{pass}.

\lead{Crossings near an isolated block}
For an orbit in $F_I$, suppose its $\alpha$- or $\omega$-limit
set $L$ meets $M$ and contains a point outside $M$. Choose a closed isolating
neighborhood $N$ of $M$ in $F_I$ omitting that point, with
boundary taken relative to $F_I$. Along the defining
orbit, visits arbitrarily close to $M$ are bracketed by crossings
of $\partial N$ in the same time tail. The times from the preceding
crossing and to the following crossing diverge, by compactness
and invariance of $M$. Limits of the two sequences of crossing
points lie in $L\setminus M$. One has its entire future in $N$,
the other its entire past there. Their corresponding limit sets
are in $M$ by isolation. The same argument applies when $L$ is
the closure of an invariant family of complete orbits whose two
limits avoid $M$. Each approximating orbit must leave $N$ in
both directions, since a limit set inside $N$ would lie in $M$.

\subsection{Adjoining the open stratum}

Suppose $Y_I$ already has a Morse decomposition indexed by the SCCs
of $\gproper I$. Require that all ergodic labels on each block
belong to its indexing component, that connections respect directed
reachability, and that the blocks of singleton components have
single support. Number the components in a linear extension of the reachability
order. Distinct components have distinct ranks, with arrows between
them pointing forward. The following step extends the induction
over faces in \cite[Appendix~A]{HS}.

\begin{lemma}\label{merge}
If $\gproper I$ is acyclic, one can adjoin a single block in
$F_I^\circ$ when needed, with all connections respecting reachability
in $\glabel I$. If $C$ is the only nonsingleton component and satisfies \textup{(i)} of Theorem~\ref{facecriterion}, one can
instead enlarge its block, keeping the order and reachability of
the proper components. The only possible additional ergodic label
on the enlarged block is $I$.
\end{lemma}
\begin{proof}
Call the blocks of singleton components external. We show first
that a limit set $L$ meeting an external block must be contained
in it. Suppose otherwise and consider the earliest and latest
blocks on $Y_I$ met by $L$. If the earliest is external, the
incoming orbit from the crossing argument belongs to $F_I^\circ$.
An incoming orbit in $Y_I$ would have a past limit in a still
earlier block met by $L$. Thus this earliest label is negative
in $I$. Likewise an external latest label is positive in $I$.

If both extremes are external and distinct, the latest points
to the earliest by \eqref{edge}. If one extreme is $C$ and the
other external, condition (i) gives a path from the latest to the
earliest. Either conclusion contradicts the order. If the extremes coincide, the only block met is
external and its label would be both positive and negative.
This proves the assertion.

Let $K$ consist of the points in $F_I$ whose two limit sets avoid
all external blocks. Its closure cannot meet an external block.
Indeed the crossing argument for invariant families would give the
same contradiction at the extremes met by $\overline K$. Since
$\overline K$ is invariant, it follows that $\overline K\subset K$.
On $Y_I$ the original decomposition gives
\[
 K\cap Y_I=
 \begin{cases}
 \varnothing &\text{in the acyclic case},\\
 \text{the original block of } C &\text{in the second case}.
 \end{cases}
\]
Every limit set avoiding the external blocks is contained in $K$
by its own compact invariance. A point with both limits in $K$
belongs to $K$ by definition. An orbit outside an external block
cannot have both limits there, by the decomposition on $Y_I$ or
the opposite signs required by \eqref{pass} in $F_I^\circ$.

In the acyclic case the nonempty blocks now all have single
support. Each connection gives an edge, and \eqref{shortcut}
excludes any new cycle. A nonempty $K$ carries an ergodic
probability of label $I$. Conversely any such probability gives
full measure to $K$ by recurrence. In the second case use $K$
as the enlarged block of $C$. An interior connection from an
external block to $K$ starts at a positive label, which reaches
$C$ by (i). A connection in the other direction ends at a
negative label reached from $C$. Connections on $Y_I$ retain their
order, and those between external blocks in the open stratum
give edges by \eqref{pass}. The description of $K\cap Y_I$ gives
the assertion on ergodic labels.
\end{proof}

\subsection{Combining the faces}\label{group}

Two elementary operations on Morse decompositions finish the proof.
First, consecutive blocks may be grouped if we include all orbits
whose two limits are in the group. To see compactness, let $a(q)$
and $b(q)$ be the indices of the past and future blocks. We claim
that $\{q:a(q)\ge r\}$ is closed. If its closure contains a point
of past index $k<r$, choose the least such $k$. Move this point
backward until its whole past lies in the interior of an isolating
neighborhood of block $k$ disjoint from the other blocks. Nearby
approximating points must exit in backward time, and their first
backward exit times diverge. A limit of exit points lies in the
same invariant closure outside block $k$, with future limit in that
block. Its past index is smaller than $k$, a contradiction. Time
reversal gives closedness of $\{q:b(q)\le s\}$. Intersecting the
two closed sets gives exactly the desired group for $r,\ldots,s$.

Second, suppose finitely many closed invariant pieces cover a
compact flow. Give their local blocks ranks weakly increasing
along connections. Order by rank, retaining the old order within
ties. Every connection still goes forward, so this is again a
Morse order. Group equal ranks as above. If on overlaps the two limit
ranks are independent of the piece, we can take the union of all
groups of each rank. Indeed membership in this union means exactly
that both limits have that rank. The unions are disjoint and
compact, and connections between them strictly increase rank.
Agreement on overlaps follows whenever the rank of a limit can
be read from any ergodic measure on it. Such a measure exists
by compactness.

\begin{proof}[Proof of Theorem~\ref{facecriterion}]
Start with $F_O=\{0\}$. For $1\le|I|\le n-2$ construct a decomposition
of $F_I$ indexed by the SCCs of $\glabel I$, with single support
for singleton components, ergodic labels in their indexing
components and connections respecting reachability. For the step
to $I$, cover $Y_I$ by its immediately smaller faces. Send each
local component to the containing SCC of $\gproper I$ and use its
topological rank. The ranks agree on overlaps by the observation
about ergodic measures. Grouping and taking unions gives the
decomposition required by Lemma~\ref{merge}. A singleton rank
can receive only the block of its own support on each contributing
face. Each connection between different ranks lies in one piece,
so its endpoint components are related by a path in $\gproper I$.

Apply Lemma~\ref{merge}. In the cyclic case condition (ii) puts
any new full label in the component that indexed the enlarged
block. No other components have merged by \eqref{shortcut}.
This proves the induction.

For $|I|=n-1$ use the same step, allowing the enlarged block of
$C$ to carry the label $I$ regardless of (ii). Give each block
the rank in $G$ of its indexing component. A label reassigned in
this way cannot occur on an overlap of distinct maximal faces.
Thus the preceding union construction gives a Morse decomposition
of $\Gamma_0$. An ergodic measure on such a union gives full measure to
one of the finitely many invariant faces covering it. Recurrence
then concentrates the measure on one of the original local blocks. The weight
of the global component works there by \eqref{CW}, with just one
case to check. If the label is a reassigned $I=[n]\setminus\{j\}$,
then \eqref{resident} and \eqref{CW} at its own vertex give
$r_j(\mu)>0$. Hence
\[
 w\cdot r(\mu)=w_j r_j(\mu)>0\qquad\text{for every }w\gg0.
\]
Lemma~\ref{repel} now proves permanence. For $n=1$ it applies
directly to the origin.
\end{proof}

\section{The lower bounds}\label{low}

For general systems with three species we need only the origin
and the axes of each two-species face. For Lotka--Volterra systems
with four species we must also classify the role of pairs in a
cycle. This is the only place in the lower bounds where the
affine form of the rates enters.

\subsection{Cycles on two-species faces}

The proper graph of an axis consists of $O$. On a two-species
face its possible proper labels are $O,i,j$. Since opposite
edges are impossible, a cycle must be $O\to i\to j\to O$ up
to relabeling. It contains every proper label. Moreover, if the
full label $ij$ occurs, the two signs in $i\to j$ give
$i\to ij\to j$. Thus both requirements in
Theorem~\ref{facecriterion} hold on every two-species face.
This proves the implication in Theorem~\ref{main} for $n\le3$,
even if there are several positive equilibria on an axis or some
intrinsic growth rates are negative.

\subsection{Resident pairs for affine rates}\label{bary}

For \eqref{LV}, let $\bar X=\int X\dd\mu$ for an ergodic
probability on $\Gamma_0$. Affinity gives
\begin{equation}\label{baryrate}
 r(\mu)=b-B\bar X,\qquad
 \bar X_i>0\ \Longleftrightarrow\ i\in S(\mu).
\end{equation}
By \eqref{resident}, $\bar X$ is an equilibrium.
Conversely every boundary equilibrium carries a point mass.
Thus solving the equilibrium equations gives all possible boundary
rate vectors, including those of nonstationary ergodic measures
\cite{HS}. We call a support \emph{feasible} when the corresponding
resident equations have a solution positive on precisely that support.

The sign hypothesis at $O$ gives $b_i\ne0$. Global existence
on the axes implies $B_{ii}\ge0$, as a negative $B_{ii}$ gives
finite-time blowup for large initial data. Compact attraction
further gives $B_{ii}>0$ if $b_i>0$. Consequently the feasible
axes are exactly those with $b_i>0$.

\lead{Recovery of the affine rates}
Suppose $n\ge2$ and $b\gg0$. Write $\rho_i=b_i/B_{ii}$.
At the origin and the $i$th axis equilibrium we have
\[
 r(O)=b,\qquad r(i)=b-\rho_i B_{\cdot i}.
\]
Thus the data $\mathfrak D(f)$ recover every column of $B$, since
the point mass at $\rho_i e_i$ gives $\rho_i$ as well. Even if
we keep just the numerical vectors indexed by these labels,
the change $X_i=\rho_i Y_i$ gives
\[
 \dot Y_j=Y_j\left(r_j(O)-\sum_{i=1}^n
           \big(r_j(O)-r_j(i)\big)Y_i\right).
\]
This change preserves permanence. Hence the pair in
Theorem~\ref{paired} cannot occur among these affine systems.

\begin{lemma}\label{pair}
Every feasible pair $ij$ contains at least one feasible axis.
Either all its feasible member axes point to $ij$, or both are
feasible and $ij$ points to both.
\end{lemma}
\begin{proof}
A two-species plane with positive cross effects $-B_{ij},-B_{ji}$
cannot admit $v\gg0$ with $-Bv\gg0$ in that plane. Indeed for
large $R$ the quadrant $X\ge Rv$ would be forward invariant.
On its $i$-edge the $i$th rate is at least $b_i-R(Bv)_i>0$,
and the other edge has the same property. Such quadrants are
incompatible with a compact global attractor. If $b_i,b_j<0$,
a feasible equilibrium would give such a $v$, since both cross
effects would have to be positive and $-Bv=-b$.

Take $b_i>0$ and put $D=B_{ii}B_{jj}-B_{ij}B_{ji}$.
Elimination at the pair equilibrium gives
\[
 DX_j=B_{ii}r_j(i),\qquad r_j(i)=b_j-B_{ji}b_i/B_{ii}.
\]
If also $b_j>0$, then $DX_i=B_{jj}r_i(j)$. In particular
$D\ne0$ and, when both axes exist, the two signs coincide.
If $b_j<0$, feasibility forces $-B_{ji}>0$. A negative determinant
would give $-B_{ij}>0$ and permit the choice
\[
 \frac{B_{ii}}{-B_{ij}}<\frac{v_j}{v_i}
 <\frac{-B_{ji}}{B_{jj}},
\]
with upper endpoint $+\infty$ if $B_{jj}=0$. This again gives
$-Bv\gg0$. Thus $D>0$ in this case and $r_j(i)>0$.
\end{proof}

\subsection{Three-species faces of a four-species system}

Fix $I=\{i,j,k\}$. The origin has no incoming edge in $\gproper I$
by Lemma~\ref{pair}. A cycle using only axes must visit all three.
The invasion signs on each pair then disagree, so there are no
feasible pairs. The axes form the only nonsingleton component $C$.
The only other label is $O$, positive in $I$ and pointing to $C$.
This verifies (i) of Theorem~\ref{facecriterion}. The full label
$ijk$, if realized, is incomparable with the axis cycle inside
this face. Since $|I|=n-1$, condition (ii) is unnecessary.

Now let a cycle contain the pair $ij$. Its missing rate within
$I$ has one of two signs.

\begin{itemize}
\item If $r_k(ij)>0$, no label containing $k$ can precede $ij$.
Its immediate predecessor on the cycle is a member axis. Lemma~\ref{pair}
then rules out either member as successor. An edge to $k$ would
give $r_i(k),r_j(k)<0$, leaving $k$ without a successor. Thus
the next label is another pair, negative in $I$ because the
species lost in the step has negative rate there.
\item If $r_k(ij)<0$, its immediate successor must be a member axis, so
neither member can precede the pair. An edge from $k$ would
give $r_i(k),r_j(k)>0$, leaving no possible predecessor of $k$
on the cycle. The preceding label is therefore another pair,
positive in $I$.
\end{itemize}

Every nonsingleton component in this case contains a positive
and a negative label. Two such components would have edges in
both directions between them and hence coincide. The criterion
again applies. Together with the two-species argument this proves
the Lotka--Volterra lower bound in Theorem~\ref{main}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 n/.style={rounded corners=2pt,draw=teal,fill=pale,minimum width=1.05cm,minimum height=.63cm},
 a/.style={-{Stealth[length=2mm]},draw=ink,line width=.7pt},
 lab/.style={font=\small\bfseries,text=ink}]
 \node[lab] at (0,1.95) {Two-species face};
 \node[n] (o) at (0,1.08) {$O$};
 \node[n] (i) at (-2,0) {$i$};
 \node[n] (j) at (2,0) {$j$};
 \node[n] (p) at (0,-1.08) {$ij$};
 \draw[a](o)--(i); \draw[a](i)--(j); \draw[a](j)--(o);
 \draw[a](i)--(p); \draw[a](p)--(j);
 \begin{scope}[xshift=7.3cm]
   \node[lab] at (0,1.95) {Three-species Lotka--Volterra face};
   \node[n] (oo) at (0,1.08) {$O$};
   \node[n,minimum width=2.9cm] (g) at (-1.85,-.24) {$i\to j\to k\to i$};
   \node[n,minimum width=1.4cm] (h) at (1.85,-.24) {$ijk$};
   \draw[a](oo)--(g); \draw[a](oo)--(h);
 \end{scope}
\end{tikzpicture}
\caption{Face graphs when the full label occurs. On the left $ij$
lies on a cycle. On the right the axis cycle is contracted, and
neither lower vertex reaches the other. In dimension four the
weight of the axis cycle still works at $ijk$.}\label{fig:faces}
\end{figure}

In both constructions attaining the thresholds, the decisive
cycle occurs in a face of codimension two. The competitive example
uses the triangle on the right of Figure~\ref{fig:faces}. At its
center two missing species have opposite growth rates. Unlike the
case of a single missing species, the ratio of their weights now
matters.

\section{Five strictly competing species}\label{ex}

At the equilibrium with residents $1,2,3$ in the example below,
the fourth species can invade and the fifth declines. The branch
along which species~4 invades leads to a second equilibrium where
species~5 can invade. The difficulty is to bring the first three
species back together after this second invasion. The graph
calculation locates both equilibria and shows why the graph
gives no such return.

\subsection{Population sizes and frequencies}

Take
\begin{equation}\label{mat}
 b=\one,\qquad B=2\one\one^{\mathsf T}-A,\qquad
 A=\frac1{200}
 \begin{pmatrix}
 0&-100&200&-1&-60\\
 200&0&-100&-113&200\\
 -100&200&0&37&180\\
 -2&226&-100&0&-60\\
 -30&-20&-20&20&0
 \end{pmatrix}.
\end{equation}
All entries of $B$ lie in $[87/100,513/200]$. For total mass
$N=\sum_i X_i>0$, write $p_i=X_i/N$ and $M=p^{\mathsf T}Ap$.
Then
\[
 \dot N=N\big(1-(2-M)N\big),\qquad
 \dot p_i=Np_i\big((Ap)_i-M\big).
\]
Since $2-M=p^{\mathsf T}Bp$ belongs to the same positive interval,
logistic comparison gives a compact absorbing set and hence a
compact global attractor. Every nonzero solution eventually has
mass bounded above and bounded away from zero by constants
independent of the initial condition. In particular
$\sigma=\int_0^t N(v)\dd v$ tends to infinity.

The frequencies evolve on $\Del=\{p\ge0:\sum_i p_i=1\}$ according
to the replicator equation
\begin{equation}\label{rep}
 p_i'=p_i g_i(p),\qquad g_i(p)=(Ap)_i-M,
\end{equation}
where the prime denotes differentiation in $\sigma$. Given a
frequency orbit, the linear equation $N'=1-(2-M)N$ recovers the
mass for any $N(0)>0$. Thus a return that drives a frequency
arbitrarily close to zero also drives the corresponding population
arbitrarily close to zero.

\lead{Resident equilibria}
By \eqref{baryrate}, the mean population of any ergodic measure
with label $I\ne O$ solves $B_{II}X_I=\one_I$ and vanishes off
$I$. Write $D_I=\det B_{II}$ and let $D_{I,i}$ be the determinant
with column $i$ replaced by ones. For \eqref{mat}, direct
evaluation gives $D_I\ne0$ on all 31 nonempty supports. The test
for feasibility is $D_{I,i}D_I>0$ for every $i\in I$. The table
gives a coordinate with $D_{I,i}D_I<0$ for each rejected support.
\begin{center}
\small
\begin{tabular}{@{}cl@{}}
\toprule
Coordinate & Rejected supports\\
\midrule
1 & $12$\\
2 & $23,24,234,235$\\
3 & $13,34,135,345,1345$\\
4 & $1234,2345$\\
5 & $25,35,45,125,145,1235,1245$\\
\bottomrule
\end{tabular}
\end{center}
The twelve remaining supports include the full set. At a nonzero
equilibrium the mass and population invasion vector are
\[
 N=\frac{1}{2-M},\qquad r=\frac{g(p)}{2-M}.
\]
These same population rates apply to every ergodic measure with
the given support, by uniqueness of the solution to the resident
equations.

For example, at $123$ the three residents have equal frequencies
and $M=1/6$. The fourth and fifth entries of $Ap$ are $31/150$
and $-7/60$, so their frequency rates are $1/25$ and $-17/60$.
The weight at this label must therefore satisfy
\[
 \frac{w_4}{w_5}>\frac{85}{12}.
\]
The factor $1/(2-M)=6/11$ cancels in this comparison but enters
the numerical margins below.

\needspace{9\baselineskip}
\subsection{The two nontrivial graph components}\label{table}

It is useful to record the frequency rates $g$ since they will
also determine the lengths of the visits to the equilibria. The
origin has population rates $\one$. At every other boundary label
the rates are as follows.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Support & $g_1$ & $g_2$ & $g_3$ & $g_4$ & $g_5$ \\
\midrule
$1$&0&1&$-1/2$&$-1/100$&$-3/20$\\
$2$&$-1/2$&0&1&$113/100$&$-1/10$\\
$3$&1&$-1/2$&0&$-1/2$&$-1/10$\\
$4$&$-1/200$&$-113/200$&$37/200$&0&$1/10$\\
$5$&$-3/10$&1&$9/10$&$-3/10$&0\\
\midrule
$123$&0&0&0&$1/25$&$-17/60$\\
$14$&0&$-1/25$&$-1/25$&0&$1/50$\\
$124$&0&0&$-487/8503$&0&$577/42515$\\
$134$&0&$-451/3402$&0&0&$292/8505$\\
$15$&0&$11/10$&$1/15$&$-1/150$&0\\
\midrule
$245$&$-98897/473490$&0&$232741/473490$&0&0\\
\bottomrule
\end{tabular}
\end{center}
The table and \eqref{edge} give 36 edges on 12 vertices. The
cycles $1\to2\to3\to1$ and $2\to4\to5\to2$ join all five
singletons in a component $C_1$. None has an edge to a larger
label. The two cycles
\[
 123\to124\to14\to15\to123,\qquad
 123\to134\to14\to15\to123
\]
join five more labels in a component $C_2$. The only successor of
$245$ is $3$, and the origin has no predecessor. Contracting the
components gives the graph below. The table beneath it uses the
population rates $r$, including the factor $1/(2-M)$.
\begin{center}
\begin{tikzpicture}[n/.style={rounded corners=2pt,draw=teal,fill=pale,minimum width=1.42cm,minimum height=.62cm},
 a/.style={-{Stealth[length=2mm]},draw=ink,line width=.7pt}]
 \node[n] (o) at (0,0) {$O$};
 \node[n] (c2) at (3,0) {$C_2$};
 \node[n] (b) at (6,0) {$\{245\}$};
 \node[n] (c1) at (9,0) {$C_1$};
 \draw[a](o)--(c2); \draw[a](c2)--(b); \draw[a](b)--(c1);
 \draw[a](o) to[bend left=14] (b); \draw[a](c2) to[bend right=14] (c1);
 \draw[a](o) to[bend left=21] (c1);
\end{tikzpicture}
\par\smallskip
\begin{tabular}{@{}llr@{}}
\toprule
Component & $w$ & $\min w\cdot r$ \\
\midrule
$\{O\}$ & $(1,1,1,1,1)$ & $5$\\
$C_2$ & $(1,5,1,580,78)$ & $170284/340685$\\
$\{245\}$ & $(1,1,3,1,1)$ & $299663/463885$\\
$C_1$ & $(40,22,1,29,133)$ & $47/200$\\
\bottomrule
\end{tabular}
\end{center}
In particular \eqref{CW} holds. The graph places $123$ and $14$
in $C_2$ and the singleton label $5$ in the terminal component $C_1$.
There is no graph path from $5$ back to $123$.

\section{A return through two graph components}\label{tube}

Write $p=(p_1,p_2,p_3,y,z)$ and denote the equilibria with labels
$123,14,5$ by
\[
 P=(1,1,1,0,0)/3,\qquad Q=(1,0,0,2,0)/3,\qquad Z=e_5.
\]
The return starts near $Q$, where $z$ is small and grows at a
logarithmic rate close to $1/50$. Thus $H=-50\log z$ measures the
time available for $p_2$ and $p_3$ to decline. Their losses will
determine how long the orbit stays near $Z$, and then how the
first three species divide their time near the vertices before
they recover together. The last part of the return, near $P$,
determines the new value of $H$.

\subsection{The connections and their transverse directions}

Use the affine coordinates
\[
 D=p_2+p_3,\qquad U=(u,v)^{\mathsf T}
     =\big(p_1-(1-z)/3,\,p_2-p_3\big)^{\mathsf T},\qquad z.
\]
Two line segments are invariant under \eqref{rep}. On their
interiors the flow is given by
\begin{align}
 P\longrightarrow Q:\quad &U=0,\quad z=0,\quad
 D'=-D(1-3D/2)/25,\label{PQ}\\
 Q\longrightarrow Z:\quad &U=0,\quad D=0,\quad
 z'=z(1-z)\big((1-z)/50+3z/10\big).\label{QZ}
\end{align}
Substitution on the whole plane $U=0$ gives
$U'=Dz(-5/12,1/20)^{\mathsf T}$. Integrating the partial
Jacobian in $U$ along the segment from $0$ to $U$ therefore gives
a smooth matrix $L$ with
\begin{equation}\label{trans}
 U'=L(U,D,z)U+Dz(-5/12,1/20)^{\mathsf T}.
\end{equation}
For example, on the first connection
\[
 L(0,D,0)=
 \begin{pmatrix}
 (1-39D)/300 &(132D-313)/900\\
 9D/8 &-(13D+8)/200
 \end{pmatrix}.
\]
Its eigenvalues are $-1/12\pm i\sqrt{3}/4$ at $P$ and
$1/300,-1/25$ at $Q$. A real change of basis puts each endpoint
matrix in rotation-dilation or diagonal form. In the resulting
Euclidean norms, continuity and \eqref{trans} give the upper
right derivative bounds
\begin{align}
 (\|U\|_P)'&\le-.08\|U\|_P+C Dz &&\text{near }P,\label{nearP}\\
 (\|U\|_Q)'&\le .004\|U\|_Q+C Dz &&\text{near }Q.\label{nearQ}
\end{align}
The small positive eigenvalue at $Q$ matters over an interval
of length $H$. We must control both the error brought in from
$P$ and the forcing during this interval. The factor $Dz$ in
\eqref{trans} permits the second estimate because $D$ decays
faster than $z$ grows.

\begin{proposition}\label{return}
Fix a sufficiently small $\delta>0$. On the section $D=\delta$
consider positive points satisfying
\begin{equation}\label{section}
 z=e^{-H/50},\qquad |U|\le e^{-.005H}.
\end{equation}
For every sufficiently large $H$ each such point returns to
$D=\delta$ with \eqref{section} satisfied for
$H_{\rm new}=(4.09+o(1))H$. The error is uniform over the
indicated points, and $|\cdot|$ is the Euclidean norm.
\end{proposition}

We prove the proposition in the next three subsections. We use
$\sigma$ as elapsed time, resetting its origin at each entrance.
All local sections are fixed independently of $H$. A passage of
bounded duration changes every logarithmic frequency by $O(1)$,
since the rates $g_i$ are bounded on $\Del$.

\needspace{9\baselineskip}
\subsection{The visits to the saddle and the fifth vertex}

\lead{Departure from $Q$}
Start at \eqref{section} and stop at $z=\alpha$, with $\alpha>0$
small and fixed. In a box $D\le2\delta$, $z\le\alpha$,
$\|U\|_Q\le c_0$ about $Q$, choose the constants so that
\[
 g_2,g_3\le-.038,\qquad .018\le g_5\le.022.
\]
Up to the first exit,
\[
 D(\sigma)\le\delta e^{-.038\sigma},\qquad
 z(\sigma)\le e^{-.02H+.022\sigma}.
\]
Consequently \eqref{nearQ} gives
\[
 \|U(\sigma)\|_Q\le C e^{.004\sigma}
 \left(e^{-.005H}+e^{-.02H}\int_0^\sigma e^{-.020v}\dd v\right).
\]
The lower bound on $g_5$ forces an exit by time
$(.02/.018)H+O(1)$. Since $.004\cdot.02/.018<.005$, the
transverse error is exponentially small throughout. Thus the
orbit exits at $z=\alpha$.

The integral of $D+z+|U|$ is $O(1)$, using the decay of $D$
from the entrance and the backward bound on $z$ from the exit.
The error in replacing each rate by its value at $Q$ is bounded
by a constant times this sum. Since $p_2,p_3\to\delta/2$ at
entrance, the duration $t_Q$ and the exit frequencies satisfy
\begin{equation}\label{Qexit}
 t_Q=H+O(1),\qquad \log p_i=-.04H+O(1)\quad(i=2,3).
\end{equation}
The exit point tends to the point of \eqref{QZ} with $z=\alpha$.

\lead{Competition between the two growing species at $Z$}
The crossing of $z=1-\beta$ along \eqref{QZ} is transverse for
fixed small $\beta>0$. By continuous dependence the nearby orbits
reach this section in bounded time with $(p_1,y)\to(\beta/3,2\beta/3)$.
The estimates for $\log p_2,\log p_3$ in \eqref{Qexit} persist.

At $Z$ the respective rates of $p_1,p_2,p_3,y$ are $-.3,1,.9,-.3$.
Stop as soon as $p_2$ or $p_3$ reaches $\beta$. Until then
$p_1+y$ decreases, so $1-z\le3\beta$ and all four rates retain
their signs with magnitudes bounded away from zero. The stop is
finite. Forward comparison for the declining frequencies and
backward comparison for the growing ones give
$\int(1-z)\dd\sigma=O(1)$. Thus replacing rates by their values at
$Z$ again costs $O(1)$ in the logarithms. A first hit by $p_3$
would require $(.04/.9)H+O(1)$ time, by which time the calculated
$\log p_2$ would be positive. Hence $p_2$ arrives first, after
$.04H+O(1)$ time. At this exit
\begin{equation}\label{Zexit}
 (\log p_1,\log y,\log p_3)=(-.012,-.012,-.004)H+O(1).
\end{equation}
The exit point approaches the edge from $Z$ to $e_2$, on which
$g_2-g_5=z+.1p_2>0$. A bounded flight to $z=\gamma$ for small
fixed $\gamma>0$ preserves \eqref{Zexit} and gives
$p_2\to1-\gamma$.

\subsection{Occupation times during cyclic recovery}\label{RPS}

Near $e_2$ the fourth species grows faster than the third. Its
small initial frequency in \eqref{Zexit} must keep it rare
throughout the recovery of the first three species. A bound on
its frequency at the end of the passage alone would leave this
point unresolved.

Put $s=p_1+p_2+p_3$, $q_i=p_i/s$ for $i\le3$, and
$R=27q_1q_2q_3$. On the face $y=z=0$, summation of the first
three logarithmic equations gives
\begin{equation}\label{div}
 (\log R)'=\frac{3\sum_{i=1}^3 q_i^2-1}{4},
 \qquad M=\tfrac12\sum_{1\le i<j\le3}q_iq_j.
\end{equation}
The first expression vanishes only at the center. Positive
superlevel sets of $R$ are compact in the open triangle, so every
positive triple on the face converges to $P$. For an unequal
positive triple the backward limit set lies on the boundary of
the triangle. Indeed, the frequency flow is complete on the
simplex, and $R$ is constant on that limit set at a value less
than one. Strict increase in the interior forces the value to be
zero. To lift this complete orbit to the population attractor, take
\[
 N(\sigma)=\int_{-\infty}^{\sigma}
  \exp\left(-\int_v^\sigma (2-M(p(a)))\dd a\right)\dd v .
\]
This solves the mass equation, with $N$ bounded above and away
from zero by the two coefficient bounds of \sect{ex}. Thus the
complete population orbit is bounded, and the change of time
covers the whole real line.

On this same face $g_5\le-.1$. For $s\ge1/2$, the formula
$(\log R)'=\sum_{i=1}^3g_i-3\sum_{i=1}^3q_i g_i$
shows that the error in the first identity of \eqref{div} is
$O(y+z)$, uniformly even for very small $q_i$.

Start at $z=\gamma$ and stop at the first of the two levels
\[
 R=1/2,\qquad y=e^{-.001H}.
\]
For $\gamma$ sufficiently small and $H$ large, $g_5\le-.08$
and $(\log R)'$ has a strictly positive lower bound until the stop.
Indeed the expression in \eqref{div} has a positive minimum on
the closed subset $R\le1/2$ of the frequency triangle, and the
bound on $g_5$ keeps $z\le\gamma$. Initially
$\log R=-.016H+O(1)$ by \eqref{Zexit}, so the duration is $O(H)$
and $\int(y+z)\dd\sigma=O(1)$.

\lead{A bound at every intermediate time}
For every initial subinterval $[0,t]$ of this passage,
\[
 \int_0^t M\dd\sigma=o(H)
\]
uniformly. Otherwise there would be subintervals with
$|\int_0^t M\dd\sigma|\ge cH$ for some $c>0$. Since $M$ is bounded,
their lengths would be comparable to $H$. A weak limit of the
corresponding empirical probabilities would then be invariant
and have nonzero mean of $M$. The integral bounds put its support
in $y=z=0$, $R\le1/2$. By recurrence and \eqref{div} it gives
no mass to the open triangle. On each open edge one species
strictly dominates the other, so recurrence confines the measure
to the three vertices. There $M=0$, a contradiction.

Let $U_i^*=\int_0^t p_i\dd\sigma$ for $i\le3$, and collect these
three integrals in a column $U^*$. With $A_0$ the upper left
$3\times3$ block of $A$, integration of the first three
logarithmic equations yields
\[
 A_0 U^*=
 \begin{pmatrix}.012\\0\\.004\end{pmatrix}H
 +\begin{pmatrix}\log p_1(t)\\ \log p_2(t)\\ \log p_3(t)\end{pmatrix}
 +o(H).
\]
Every endpoint logarithm is nonpositive. The inverse is entrywise
positive, so multiplication preserves the inequalities and gives
\[
 A_0^{-1}=\frac17\begin{pmatrix}4&8&2\\2&4&8\\8&2&4\end{pmatrix},
 \qquad
 U^*\le \begin{pmatrix}.008\\.008\\.016\end{pmatrix}H+o(H).
\]
The fourth row of $A$ therefore gives
\[
 \log y(t)\le-.012H+1.13 U_2^*+o(H)
            \le-.00296H+o(H).
\]
Uniformity in $t$ excludes the
stop at $y=e^{-.001H}$.

\lead{The losses of species four and five}
At $R=1/2$ each of $p_1,p_2,p_3$ is bounded below by a fixed
positive number. The endpoint logarithms are now $O(1)$, so
\[
 U^*=(.008,.008,.016)^{\mathsf T}H+o(H).
\]
Adding the entries and using $\int(y+z)\dd\sigma=O(1)$ gives
duration $.032H+o(H)$. The last two rows of $A$, with initial
$\log z=\log\gamma$, give
\begin{align}
 \log y&=-.012H-.01U_1^*+1.13U_2^*-.5U_3^*+o(H)
        =-.01104H+o(H),\label{lossY}\\
 \log z&=-.15U_1^*-.1U_2^*-.1U_3^*+o(H)
        =-.0036H+o(H).\label{lossZ}
\end{align}
On the unperturbed triangle the level $R=1/2$ flows uniformly
into any prescribed neighborhood of $P$ by \eqref{div}. Compactness
and continuous dependence give the same entrance for the actual
orbits after a fixed additional time, preserving
\eqref{lossY}--\eqref{lossZ}.

\subsection{Contraction near the center and the next return}\label{finish}

The loss in \eqref{lossY} sets the duration of the visit to $P$.
In a small neighborhood of $P$ we have $g_4\ge.03$, $g_5\le-.27$
and \eqref{nearP}. Stop at $y=\rho$ for a small fixed $\rho>0$.
Since $z(\sigma)\le z(0)e^{-.27\sigma}$ there,
\begin{equation}\label{contract}
 \|U(\sigma)\|_P\le C e^{-.08\sigma}\big(\|U(0)\|_P+z(0)\big).
\end{equation}
The identity $D=2(1-z)/3-u-y$ shows that small $y,z,U$ suffice
to stay near $P$. By taking the entrance neighborhood small
enough, \eqref{contract} therefore prevents any earlier exit.
The hit is finite. Backward comparison for $y$ together with the
bounds for $z,U$ gives $\int(y+z+|U|)\dd\sigma=O(1)$.

At $P$ the rates of $y,z$ are $1/25,-17/60$. Integrating up to
the hit and applying \eqref{contract}, we obtain
\begin{align*}
 t_P&=25\cdot.01104H+o(H)=.276H+o(H),\\
 \log z_{\rm out}&=-\big(.0036+(17/60)\cdot.276\big)H+o(H)
                 =-.0818H+o(H),\\
 |U_{\rm out}|&\le \exp\big(-.02208H+o(H)\big).
\end{align*}
The exit tends to the point $y=\rho$ of \eqref{PQ}. Choose
$\rho$ with $D>\delta$ at that point. The flight to $D=\delta$
takes bounded time by transversality, so $z$ changes by a bounded
factor. Equation \eqref{trans} bounds the final transverse error
by $C(|U_{\rm out}|+z_{\rm out})$. At this crossing we have
\begin{equation}\label{gain}
 H_{\rm new}=-50\log z_{\rm new}=\frac{409}{100}H+o(H),
 \qquad |U_{\rm new}|\le \exp(-.02208H+o(H)).
\end{equation}
The margin $.02208-.005\cdot4.09=.00163>0$ restores
\eqref{section}. All local estimates used fixed constants and
sections, and the empirical measure argument applied to arbitrary
sequences of initial subintervals. The estimates are therefore
uniform, completing the proof of Proposition~\ref{return}.\qed

\subsection{The limiting populations and their incompatible weights}

The passage estimates can be read directly from the following
table. Each entry is the coefficient of $H$ up to an error $o(H)$
in the unscaled quantity. The bounded flights do not affect these
coefficients.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrrr@{}}
\toprule
End of passage & Duration & $-\log y$ & $-\log z$ \\
\midrule
Near $Q$ & $1$ & $0$ & $0$ \\
Near $Z$ & $.04$ & $.012$ & $0$ \\
Cyclic recovery & $.032$ & $.01104$ & $.0036$ \\
Near $P$ & $.276$ & $0$ & $.0818$ \\
\bottomrule
\end{tabular}
\end{center}

\lead{Iteration}
Taking $U=0$ in \eqref{section} gives positive initial frequencies
for every large $H$. Successive crossings can be chosen with
$H_{k+1}\ge4H_k$. Their times diverge by \eqref{Qexit}, and $z$
tends to zero at the crossings. In fact $\min_i p_i$ tends to
zero throughout the orbit. Near $Q$ use the exponential bounds
on $z$ in the first half of the visit and on $D$ in the second.
Both $p_2,p_3$ remain small on the flight to $Z$. During the
visit to $Z$, $p_3$ increases only to the exponentially small
value in \eqref{Zexit}. On the next flight and during cyclic
recovery, $y$ stays small. From the end of that recovery back to
the section, $z$ stays small.

At the midpoints of the long visits to $Q,Z,P$ the frequencies
tend to these three equilibria, respectively. Indeed the forward
and backward exponential bounds hold on intervals of diverging
length around each midpoint. To identify the limits of the populations themselves,
solve $N'=1-(2-M)N$ on the interval preceding a midpoint.
The coefficient $2-M$ has a positive lower bound, so the initial
mass contributes an exponentially small term. The remaining term
tends to $1/(2-M(V))$ when $p$ tends uniformly to $V$ there.
Since the three supports $14,5,123$ cover all species and have
empty intersection, the mass bounds and these limits give
\eqref{oscillate}.

The strict inequalities $H>H_0$ and $|U|<e^{-.005H}$ define a
nonempty relatively open subset of $D=\delta$ for a sufficiently
large iteration threshold $H_0$. Since $D'<0$ there, short time
translates fill an open set of frequencies. Allowing any positive
initial mass gives the open set in Theorem~\ref{osc}.

\lead{An obstruction to a common weight}
Adding the rates over one return explains why the weights on
$C_1$ and $C_2$ cannot be combined. At the two crossings all
logarithms other than $\log z$ are bounded, while the change in
$\log z$ is $-(.0818-.02)H+o(H)$. Divide the integrated rates
by $H$ and use the occupation times from \sect{RPS}. This gives
the exact identity
\[
 \begin{aligned}
 g(Q)+.04g(Z)&+.008g(e_1)+.008g(e_2)\\
             &+.016g(e_3)+.276g(P)=-.0618e_5 .
 \end{aligned}
\]
It can also be checked directly in the table of \sect{table}.
Each term on the left is a positive multiple of its population
rate vector. A common positive weight would give a positive
scalar product on the left and a negative one on the right.
The calculation of the return shows how the six coefficients
arise along one positive orbit. In particular the recovery from
the vertices in $C_1$ to the center in $C_2$ occurs repeatedly
despite the absence of a graph path in that direction.

\section{Splitting a competitor in higher dimensions}\label{lift}

We can retain strict competition while increasing the dimension by
replacing species~5 by several populations. Equal proportions will
recover the original dynamics. Unequal proportions, including
absent populations, create additional faces on which the weights
must still work.

\begin{proposition}\label{split}
For every $k\ge2$ there is a strictly competitive counterexample
in dimension $4+k$ with rational coefficients, $b=\one$ and all
diagonal entries of the competition matrix equal to $2$.
\end{proposition}

\begin{proof}
In the first four equations of \eqref{LV} with matrix \eqref{mat},
replace $X_5$ by
$Y=\sum_{a=1}^k Y_a$. Give population $Y_a$ the per capita rate
\begin{equation}\label{copies}
 h_a=1-\sum_{j=1}^4 B_{5j}X_j-2Y-\lambda(Y_a-Y/k),
 \qquad \lambda=1/10.
\end{equation}
All competition coefficients remain positive, so the total mass
again satisfies the logistic bounds needed for a compact global
attractor. On the invariant subspace $Y_a=Y/k$ the variables
$(X_1,\ldots,X_4,Y)$ follow the original equations. The positive
orbit constructed in \sect{tube} lifts to this subspace and
proves failure of permanence.

\lead{Equilibria with missing copies}
Project a label to $[5]$ by replacing any nonempty set of copy
indices by $5$. At an equilibrium with $q\ge1$ resident copies,
subtraction of their rate equations gives $Y_a=Y/q$ for each
resident. In the projected equilibrium equations only the last
diagonal entry changes, from $2$ to
\[
 2+\xi,\qquad \xi=\lambda(1/q-1/k)\in[0,1/10].
\]
Each absent copy then has invasion rate $\lambda Y/q>0$. With no
copies present, their common rate is the original fifth rate.

For a projected support containing $5$, the determinant and
Cramer numerators of the resident equations are affine in $\xi$.
So are the numerators of the missing rates among the first four
coordinates and of their weighted sums over the common denominator.
It suffices to check the two endpoints. At $\xi=0$ the data are
those of \sect{ex}. At $\xi=.1$ the sixteen determinants have the
same respective signs as at zero. Each rejected support still has
the negative coordinate displayed in \sect{ex}, and each retained
support has all resident coordinates positive. The endpoint rates
and weighted sums for the latter supports are given below, with
the projected fifth rate zero.
\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Support & $r_1$ & $r_2$ & $r_3$ & $r_4$ & $w\cdot r$\\
\midrule
$5$ & $-2/21$ & $11/21$ & $10/21$ & $-2/21$ & $38/7$\\
$15$ & 0 & $79/149$ & $16/149$ & $-2/745$ & $179/149$\\
$245$ & $-80591/963139$ & 0 & $238391/963139$ & 0 & $634582/963139$\\
$12345$ & 0 & 0 & 0 & 0 & ---\\
\bottomrule
\end{tabular}
\end{center}
Thus throughout the interval all feasibility tests and missing
signs persist, as do the strict weighted inequalities at proper
projected labels. The barycenter identity \eqref{baryrate} extends
these computations to every boundary ergodic measure.

\lead{Weights on the enlarged graph}
Adjoin the full label $[5]$ to the original graph using
\eqref{edge}. Each edge of the enlarged system projects either
to equality or to an edge of this augmented graph. Indeed, each
gain or loss of one of the first four indices has its original
sign. A gain of $5$ starts on a face without copies, and a loss
of $5$ ends on such a face, so the corresponding sign also agrees.

By \eqref{shortcut}, each passage through $[5]$ can be replaced
by a direct edge. Hence the proper projections of any one new
SCC belong to a single old SCC.

Use the weight of that old component, dividing its fifth entry
equally among the $k$ copies. For $q=0$ the scalar product is
unchanged. For $q>0$ and a proper projection, the first four terms
already have positive sum, and each absent copy adds a positive
term. A boundary label projecting to $[5]$ omits at least one
copy and admits every positive weight. This also covers a component
with no proper projection, proving \eqref{CW}.

Finally let $\widetilde B$ be the enlarged matrix. Multiplying
each population coordinate by $\widetilde B_{ii}/2$ gives a
matrix with entries $2\widetilde B_{ij}/\widetilde B_{jj}$. This
positive diagonal conjugacy preserves supports, per capita rates
at corresponding points, and failure of permanence. It gives
the required diagonal entries.
\end{proof}

This completes the Lotka--Volterra part of Theorem~\ref{main}.
The equal proportions used here single out an invariant subspace.
Section~\ref{openrob} will give families in which failure of
permanence persists under independent changes of the coefficients.

\section{A cyclic passage with four species}\label{smooth}

A triangle can occupy a two-species face. Take its vertices to be
the origin and the unit points on the two axes, and let the
coordinates on the triangle be $a=1-x-y$, $x$ and $y$. To orient
its edges cyclically we need $y$ to decline near the origin and to
have an equilibrium at $y=1$ on its axis. A dissipative scalar
Lotka--Volterra equation with negative intrinsic rate would make
$y$ decline everywhere on that axis.

We give the other two species, $z$ and $w$, different roles. As the
orbit moves into the triangle, $z$ must recover from a small value
while $w$ remains small. Large $z$ then suppresses $y$ until $w$
recovers and drives $z$ down. We shall measure a return by the
change in $-\log y$. The main estimate concerns the first part of
the return, where one of the boundary communities favors the growth
of $w$.

\subsection{Two products on the triangle}
Write $X=(x,y,z,w)$ in species order and put
\[
 s=x+y,\qquad a=1-s,\qquad m=ax+ay+xy,\qquad A=axy .
\]
For $s\le1$ define
\[
 (F_0,F_1,F_2)=(2y-x-m,\ 2a-y-m,\ 2x-a-m).
\]
The identity $aF_0+xF_1+yF_2=0$ gives $\dot a=aF_0$ when
$\dot x=xF_1$ and $\dot y=yF_2$. Set
\[
 b=.001,\qquad c=.004,\qquad q=ax^b y^c,\qquad G=F_0+bF_1+cF_2 .
\]
In the open triangle $A\le q\le1$ and
\begin{equation}\label{prod4}
 (\log A)'=1-3m,\qquad (\log q)'=G .
\end{equation}
The first derivative is half the sum of the squares of the three
pairwise differences among $a,x,y$. It vanishes only at the center.
The second product has a much smaller power of $y$. Starting
with $y=e^{-T}$ and $x$ bounded away from both endpoints of
$(0,1)$, we have $-\log A=T+O(1)$ but $-\log q=cT+O(1)$.
This difference will bound the time available for $w$ to grow.

\lead{Extension of the rates}
For $l<h$ let $\chi_{l,h}(t)$ be zero for $t\le l$, one for
$t\ge h$, and
\[
 \frac{\exp(-1/(t-l))}{\exp(-1/(t-l))+\exp(-1/(h-t))}
 \qquad(l<t<h).
\]
Write $[d,e]_u=(1-u)d+ue$ for scalar or vector interpolation and
$u\vee v=1-(1-u)(1-v)$ for $u,v\in[0,1]$. Extend the three
functions $F_i$ by setting
\[
 (F_0,F_1,F_2)=
 [(2y-x-m,2a-y-m,2x-a-m),(2,-1,2-s)]_{\chi_{1,1.5}(s)}
\]
on the whole quadrant, retaining the definition of $G$.
The following functions specify the transitions between stages.
\[
\begin{aligned}
 U&=\chi_{.01,.02}(A),                 & V&=\chi_{.0005,.001}(z),\\
 D&=5\chi_{.25,.5}(z),                & J&=\chi_{.5,1}(D),\\
 L&=\chi_{1.5,2}(z),                  & P&=\chi_{1,2}(w),\\
 I&=\chi_{1,1.25}(z)\chi_{.002,.005}(x),
                                       & N&=\chi_{.6,.75}(z)P,\\
 B&=L\vee\big(\chi_{.8,1}(z)(1-\chi_{.003,.005}(y))\big),
                                       & H&=100(3-z).
\end{aligned}
\]
Our smooth per capita rates are
\begin{equation}\label{four}
\begin{aligned}
 f_1&=[F_1,.7-s]_L+
   2P\chi_{.1,.25}(z)\chi_{.25,.5}(y)(1-\chi_{2,3}(s)),\\
 f_2&=[F_2,-100]_B,\\
 g&=[G-D,[-1+2P,H]_V]_U,\qquad \tilde g=[g,H]_I,\\
 f_3&=[\tilde g,-10]_N,\qquad f_4=-1+9(U\vee J)-w .
\end{aligned}
\end{equation}
The additive term in $f_1$ lets $x$ invade a community of $y,z,w$.
It vanishes on the part of the return where we use \eqref{prod4}.

The set $K_0=\{s\le3,\ z\le4,\ w\le9\}$ in the orthant is
forward invariant and absorbs bounded sets. Indeed $s\ge3$ gives
$f_1,f_2\le-1$ and $w\ge9$ gives $f_4\le-1$. To bound $f_3$,
observe that $G\le2+2b+2c$ on the triangle. For $1\le s\le1.5$,
$m=s(1-s)+xy\ge-.75$, so $F_0\le3.75$, $F_1\le0$ and
$F_2\le4.25$. The continuation for $s\ge1.5$ gives $G<4$ there
as well. Thus $z\ge4$ implies $f_3\le-1$ since $D=5$ and $V=1$.
These bounds give global existence and a compact global attractor.

\lead{Comparison at small and large \(z\)}
As long as the additive term in $f_1$ vanishes, the orbit
cannot leave the triangle. On $s=1$, using $B\ge L$, we get
\[
 \dot s=(B-L)y(-100-F_2)+L(-.3x-100y)\le0.
\]
For $1<s<1.5$ the expression for $F_1$ before interpolation is
$a(2-s)-(1+x)y<0$, and $F_1=-1$ for $s\ge1.5$.
On the triangle with $z\le.5$, either $w\le1$ or $y\le.25$
suffices for \eqref{prod4}. If also $A\le.01$, we obtain
\begin{equation}\label{low4}
 f_3=G-D,\qquad (\log(q/z))'=D,\qquad f_4\le-1+18D,
\end{equation}
with the logarithm taken where $q,z>0$. The inequality uses
$J=0$ for $D\le.5$ and $J\le1$ elsewhere. Thus a single integral
measures both the change of $q/z$ and the possible gain of $w$
over its baseline rate $-1$.

The following large-$z$ estimates will also apply to the polynomial
approximation in \sect{polythreshold}. Suppose the orbit stays in the triangle with
$w\le1$, and starts at $z=1.5$ with $x\ge.01$. For $x\ge.005$
and $1.5\le z\le2$ we have $I=1$, $f_3=H\ge100$ and $f_1\ge-3$.
Even with the weaker bounds $f_3\ge99$, $f_1\ge-4$, the time to
$z=2$ is at most $\log(4/3)/99$, leaving
$x\ge.01(3/4)^{4/99}>.009$. For $z\ge2$, $x\ge.005$, the rates
are $f_1=.7-x-y$, $f_2=-100$ and $f_3=H$. We need only
\[
 f_1\ge-y\ \text{when }x\le.65,\qquad f_2\le-99,\qquad
 f_3>0\ \text{at }z=2 .
\]
From arrival at $z=2$, or from the last downward crossing of
$x=.65$, integration gives $x\ge.009e^{-1/99}>.005$ since
$\int y\dd t\le1/99$. These strict inequalities keep $z\ge2$
and $x>.005$ as long as $w\le1$.

\subsection{The boundary communities}\label{fourbound}
At a boundary point with $x>0$ the additive term in $f_1$
vanishes along the entire orbit. Such a point can recur only if
$s\le1$, by the strict decrease of $x$ outside the triangle and
invariance after entry. On the $x$ axis the positive equilibrium
is $1$. On the $y$ axis the positive equilibria are $1,2$, since
the unmodified expression for $F_2(0,y)$ is $y^2-1$ and the
extension stays positive between the two zeros. At both zeros
$F_1=-1$ and $G=2-b$.

\lead{The face \(z=0\)}
On the open triangle \eqref{prod4} permits recurrence only at the
center. The open edge $s=1$ runs from the $x$ vertex to the $y$
vertex. On the two axes and at the planar origin $w$ declines,
whereas at the center $\dot w=w(8-w)$. The labels are
$O,1,2,12,124$.

\lead{The face \(x=0\) with \(z>0\)}
Here $U=I=0$, so $z$ decreases for $z\ge.5$. Below this level
$y$ obeys the scalar equation with rate $F_2(0,y)$, and $z$ has
rate $G-D$. At $y=0$ this rate is negative. At $y=1,2$ its zero
is given by $D=2-b$ with $.25<z<.5$. Hence $J=1$ and recurrence
requires $w=0$ or $8$. The additive term in $f_1$ changes the
missing $x$ rate from $-1$ at $23$ to $+1$ at $234$.

\lead{The face \(y=0\) with \(x,z>0\)}
The function $G(x,0)$ on $[0,1]$ is a convex quadratic with
endpoint values $2b-c=-.002$ and $-1+2c=-.992$. For $z\le1$
we have $f_3\le-.002$, since $U=I=0$. A recurrent orbit must
therefore stay at $z>1$, where $B=J=1$. Positive $w$ would force
$w=8$ at recurrence and then $f_3=-10$. This leaves $13$ with
missing rates $(-100,8)$ in positions $2,4$. It occurs at
$(.7,0,3,0)$.

\lead{The face \(w=0\) with \(x,y,z>0\)}
We show that $f_4=8$ at every recurrent point here. This holds
for $z\ge.5$ since $J=1$. Starting below $.5$ with $A\le.01$,
the orbit cannot cross $.5$ while $A\le.01$, since there
$f_3=G-5<0$. The case $A=0$ lies on the directed open edge
$s=1$. For $A>0$, \eqref{prod4} forces $A$ to reach $.01$
if initially smaller. Once $A\ge.01$, the inequality $y\ge A$
keeps $B=0$ up to $z=1.5$, so the planar equations continue to
hold. A hit of $z=1.5$ has $x\ge A\ge.01$. The large-$z$
comparison then precludes a return. In the absence of a hit,
recurrence requires the center, where $U=1$. The label $123$
occurs there with $z$ a zero of $[-1,H]_V$ in $(.0005,.001)$.

\lead{Weights}
By recurrence and \eqref{resident}, every ergodic rate vector is
a row of the following table.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Residents & $r_x$ & $r_y$ & $r_z$ & $r_w$\\
\midrule
$O$   & $2$ & $-1$ & $-.002$ & $-1$\\
$1$   & $0$ & $2$ & $-.992$ & $-1$\\
$2$   & $-1$ & $0$ & $1.999$ & $-1$\\
$12$  & $0$ & $0$ & $-1$ & $8$\\
$23$  & $-1$ & $0$ & $0$ & $8$\\
$13$  & $0$ & $-100$ & $0$ & $8$\\
$124$ & $0$ & $0$ & $1$ & $0$\\
$234$ & $1$ & $0$ & $0$ & $0$\\
$123$ & $0$ & $0$ & $0$ & $8$\\
\bottomrule
\end{tabular}
\end{center}
The only edge into $13$ is $123\to13$, and no edge enters $123$.
All other labels belong to one component $\mathcal D$, as seen from
the path $O\to1\to12\to124\to2\to23\to234\to O$.
The graph of components is
\[
 \{123\}\longrightarrow\{13\}\longrightarrow\mathcal D,
 \qquad \{123\}\longrightarrow\mathcal D .
\]
The vector $(1,1,1,1/4)$ works on all rows except $13$, with
minimum margin $187/250$. At $13$ the vector $(1,1,1,13)$ gives
$4$. This proves \eqref{CW}. In particular the graph allows a
large weight on $w$ at $13$ even though $w$ declines at $O,1,2$.

\subsection{The return of the second species}\label{fourret}
Use the section
\[
 z=1/8,\qquad x\in K,\qquad y=e^{-T},\qquad 0<w\le8,
\]
where $K$ is a compact interval in $(0,1)$. The set of return
values will determine $K$. All $O(1)$ bounds below are uniform
on this section for large $T$, with constants allowed to depend
on $K$. The inequality $w\le8$ persists.

\lead{Accumulated growth of \(w\)}
Until $A=.01$, the level $z=.5$ points inward. Up to $T/4$ or a first hit of $y=.25$, the additive term in
$f_1$ vanishes and the orbit stays in the triangle. There
$F_2\le2$ gives $y\le e^{-T/2}$, ruling out this hit as well
as $A=.01$ before $T/4$. Uniform negativity of
$G$ near the axis $y=0$, $0\le x\le1$, keeps $z<.25$.
Hence $D=0$ and $w$ falls below $1$ in bounded time if necessary.
After $T/4$ stop provisionally if $w$ reaches $1$ before $A=.01$.

Throughout this passage \eqref{low4} holds, and $q/z$ can increase
only at $z\ge.25$, where $q/z\le4$. Since
$\log(q(0)/z(0))=-cT+O(1)$, we obtain
\begin{equation}\label{debt}
 \int_0^t D(z(v))\dd v\le cT+O(1),\qquad
 \log w(t)\le -t+18cT+O(1).
\end{equation}
For $t\ge T/4$ the second bound excludes the provisional stop.
The positive minimum of $1-3m$ on $A\le.01$ ensures finite arrival
at $A=.01$. There $y\ge.01$, so the elapsed time is at least
$T/2-O(1)$ and
\begin{equation}\label{lowexit}
 \log w\le-.428T+O(1),\qquad z\ge q/4\ge.0025 .
\end{equation}
Thus even a visit near $23$, with missing $w$ rate $8$, costs at
most $18cT+O(1)$ in the bound on $\log w$ relative to decay at
unit rate. The same integral ensures that $z$ has recovered.

\lead{Suppression of \(y\)}
The ascent to $z=2$ takes bounded time. Indeed, while $w\le1$,
$z\le1.5$ and $A\ge.01$, the planar equations still hold.
At $z=q/4$ we have $.0025<z<.25$, whence $V=1$, $D=0$ and
$f_3\ge G$. Thus $z\ge q/4$ persists. The positive minimum of
$1-3m$ for $.01\le A\le.02$ gives bounded time to $A=.02$
unless $z$ reaches $1.5$ first. From $A=.02$ onward, $U=V=1$
gives $f_3=H$ up to $z=1.5$. The large-$z$ comparison applies
from there. By \eqref{lowexit} and $f_4\le8$ these bounded
passages end before $w$ can reach $1$.

From $z=2$ until $w=1$ we have $x>.005$,
$\dot z=zH$, $\dot y=-100y$ and $\dot w=w(8-w)$.
This interval is finite and lasts at least $(.428T-O(1))/8$.
By its end
\begin{equation}\label{high4}
 \log y\le-5.35T+O(1).
\end{equation}
Also $x\to.7$ uniformly as $T\to\infty$, by comparison in
$\dot x=x(.7-x-y)$ using the exponential decay of $y$ and
the uniform lower bound on $x$.

\lead{Closure of the section}
On $y=0$, start from $x=.7$, $2\le z\le3$, $w=1$.
Either $z$ drops below $1$ first or $w$ reaches $2$ in bounded
time by logistic growth and remains at least $2$ while $z\ge1$.
For $z\ge1$, $w\ge2$ we have $f_3=-10$, and for $z\le1$ we
have $f_3\le-.002$.
Thus the return to $z=1/8$ is transverse and takes bounded time.
At finite times $0<x<1$ by positivity and the scalar upper
comparison $\dot x\le2x(1-x)$ on this axis. The return values
therefore lie in the interior of some compact interval
$K\subset(0,1)$, chosen independently of the starting section.

Use this $K$ at the start. By compactness and continuous dependence
at a transverse crossing, the actual returns land in $K$ for
large $T$. The bounded flight changes $\log y$ by $O(1)$, giving
\[
 T_{\rm next}\ge5.35T-O(1).
\]
For sufficiently large initial $T$ this implies
$T_{\rm next}\ge2T$ at every return. The return times tend to
infinity. Taking strict bounds on the section and allowing small
time translations gives an open set of positive initial states,
since $f_3<0$ on the section for large $T$.

\lead{The boundary limit set}
Throughout each return $\min(y,w)$ tends uniformly to zero as
the return index grows. Use the bound on $y$ until $T/4$ and
\eqref{debt} thereafter up to $A=.01$. The ascent has bounded
duration. On the first half of the long interval from $z=2$ to
$w=1$, use $f_4\ge7$ backwards from its endpoint. On the second
half use $f_2=-100$ forwards from its start. Finally apply
\eqref{high4} on the bounded descent.

At time $T/4$, $y,z,w\to0$ and $x\to1$. For the last limit,
$F_1$ is uniformly positive for $y$ small and $x$ bounded away
from $1$ on the triangle. At the midpoint of the long interval
with $z\ge2$ the state tends to $(.7,0,3,0)$. Thus the boundary
$\omega$-limit set contains representatives of $1$ and $13$.
They lie in a single boundary chain component, although
$\mathcal D$ has no path to $13$. Indeed an $\omega$-limit set
of a precompact orbit is internally chain transitive (see
\sect{projected} for the definition). For any prescribed minimum
travel time, subdivide a sufficiently late orbit segment between
visits near the two points into pieces of lengths between that
time and twice that time. Moving the subdivision points into the
limit set creates arbitrarily small jumps by uniform continuity.

To see $x$ approach zero, fix $0<\rho<.01$ small enough that
$G<0$ for $y\le\rho$ in the triangle. From time $T/4$ to the
first $y=\rho$ the planar equations apply. At $x=.9$,
$F_1\ge .1-3\rho>0$, so $x\ge.9$ persists. There $F_2>1$ and
$F_0\le2\rho-.9<0$. The passage ends in finite time, and its
duration tends to infinity since $F_2\le2$. Hence $a,z,w\to0$
at the endpoint. The limit set contains $(1-\rho,\rho,0,0)$,
and following the directed edge gives $(0,1,0,0)$ in its closure.
These points, together with the crossings of $w=1$, prove
\eqref{oscillate} for all four species, completing the proof of Theorem~\ref{osc}.\qed

\section{Rational polynomial rates in four dimensions}\label{polythreshold}

In the preceding passage $a=1-x-y$ becomes exponentially small.
A uniform perturbation of $\dot a$ can then make an arbitrarily
large change in $(\log q)'$. The proof of \eqref{debt} requires
a lower bound on this derivative throughout the passage. An upper
bound is needed only to prevent $q/z$ from crossing $4$, and on
that surface $z\le a/4$. We exploit this asymmetry in choosing
the approximation.

\begin{theorem}\label{polyfour}
In dimension four there are polynomial per capita rates with
rational coefficients
satisfying \eqref{CW} for which $\liminf_{t\to\infty}X_2(t)=0$
on a nonempty open set of positive initial states. Four is the
least possible dimension for a polynomial counterexample.
\end{theorem}

\subsection{Control of the error near the edge}
Retain the notation of \sect{smooth} and write
$P_1=2a-y-m$, $P_2=2x-a-m$. Factor the first two smooth rates as
\[
 f_i=P_i+a h_i+z^2 k_i,\qquad
 h_i=\frac{F_i-P_i}{a},\qquad k_i=\frac{f_i-F_i}{z^2}
 \qquad(i=1,2).
\]
The first quotient extends smoothly by zero on $s\le1$ by
flatness at $s=1$. The second numerator vanishes near $z=0$.
Let $R=s+z+w$, $\tau=10^{-5}$ and let $\epsilon>0$ be rational.
On the compact simplex $R\le72$ approximate $h_i,k_i,f_3,f_4$
to uniform error $\epsilon$ by rational polynomials
$h_i^*,k_i^*,p_3,p_4$. For example, take Bernstein polynomials
of sufficiently high degree with error below $\epsilon/2$ and
round the sampled values to rationals within $\epsilon/2$.
The basis functions are nonnegative and sum to one.
Put
\[
 b_i=P_i+a h_i^*+z^2(k_i^*-2\epsilon)\quad(i=1,2),\qquad
 b_3=p_3+\tau,\qquad b_4=p_4 .
\]
Choose integers $C,d>0$ so that $|b_i|\le C(R/72)^d$ for
$R\ge72$. With $N\ge d$ large enough that
$\lambda=(C+2)(R/72)^N\le\epsilon$ for $R\le36$, set
\[
 \widehat f_i=b_i-\lambda(a^2+z^2)\quad(i=1,2),\qquad
 \widehat f_j=b_j-\lambda\quad(j=3,4).
\]
For small $\epsilon$, $s\ge3$ gives $\widehat f_1,\widehat f_2
\le-1/2$, $z\ge4$ gives $\widehat f_3\le-1/2$ and $w\ge9$
gives $\widehat f_4\le-1/2$. On $R\le72$ these follow from
the strict bounds for \eqref{four} and the sign of the damping.
For $R\ge72$ the term $\lambda$ dominates $|b_i|$, and
$a^2\ge4$ when $s\ge3$. Thus $K_0$ is again forward invariant
and absorbing, and the global semiflow has a compact global attractor.

On $K_0$ the construction gives
\begin{equation}\label{constrerr}
\begin{gathered}
 \widehat f_i-f_i=a e_i-z^2 d_i,\qquad
 |e_i|\le3\epsilon,\qquad \epsilon\le d_i\le4\epsilon\quad(i=1,2),\\
 |\widehat f_3-f_3-\tau|,\ |\widehat f_4-f_4|\le2\epsilon .
\end{gathered}
\end{equation}
Wherever $f_1=P_1$ and $f_2=P_2$ on the triangle, the new
equation for $a$ differs from $aF_0$ by
$-a(xe_1+ye_2)+z^2(xd_1+yd_2)$. Consequently
\[
 -3\epsilon a\le\dot a-aF_0\le3\epsilon a+4\epsilon z^2 ,
\]
and in the open triangle
\begin{equation}\label{polybar}
\begin{aligned}
 (\log A)'&\ge1-3m-C_0\epsilon,\\
 G-C_0\epsilon&\le(\log q)'\le
 G+C_0\epsilon+4\epsilon z^2/a .
\end{aligned}
\end{equation}
One may take $C_0=150$ since $z\le4$. Choose $\epsilon$ so small
that $(C_0+3)\epsilon<\tau/2$ and $C_0\epsilon$ is less than
half the positive minimum of $1-3m$ on $A\le.02$ in the triangle.
We allow further reductions of $\epsilon$ in the boundary
analysis, always before fixing the return section.

\subsection{Persistence of the invasion signs}
The first line of \eqref{constrerr} preserves the inward inequality
at $s=1$ when the additive term in $f_1$ vanishes. It makes the
inequality strict for $z>0$. In the same circumstances
$\widehat f_1<0$ for $s>1$ in $K_0$. Indeed
$P_1\le-|a|/2$ for $1<s<1.5$, and both $-1$ and $.7-s$
are at most $-|a|/2$ throughout $1<s\le3$.
Thus a recurrent boundary orbit with $x>0$ lies in the triangle,
and strictly inside $s<1$ if $z>0$. For the strict assertion,
a short backward shift of a recurrent point at $s=1,z>0$ would
be recurrent outside the triangle.

We use two elementary consequences of recurrence. Every time
translate of a recurrent point is recurrent. Also, a scalar
coordinate cannot recur inside an interval where its derivative
has a strict fixed sign for all admissible values of the other
coordinates. A return across an intermediate level would require
the opposite direction of crossing.

\lead{The face \(z=0\)}
The edge $s=1$ is unchanged. On the $x$ axis the only positive
recurrent value is $1$, by $P_1=a(2-s)$ there for $s\le1$.
On the $y$ axis positive recurrent values approach the set
$\{1,2\}$ as $\epsilon\to0$, since $F_2(0,y)$ is bounded away
from zero off any neighborhood of these values in $[0,3]$.
In both cases, and at the planar origin, $\widehat f_4<0$ forces
$w=0$. For $x,y>0$, \eqref{polybar} excludes recurrence at
$0<A\le.02$. Then $U=1$ and
\[
 \widehat f_4=8-w+O(\epsilon),\qquad
 \widehat f_3=-1+2P+\tau+O(\epsilon).
\]
It follows that $w=0$ or $w=8+O(\epsilon)$ at recurrence.

\lead{The face \(x=0\) with \(z>0\)}
The level $z=.5$ and all larger levels have negative $z$ drift.
Below $.5$, $y=0$ is incompatible with recurrence since
$\widehat f_3<0$ there, and the positive recurrent values of $y$
are again near $1,2$. Along such a recurrent orbit
$G=2-b+o(1)$ uniformly as $\epsilon\to0$. The equation for $z$
now forces $D=2-b+\tau+o(1)$ and $.25<z<.5$.
Thus $J=1$, and the two possibilities $w=0$ and $w=8+O(\epsilon)$
give missing $x$ rates tending to $-1$ and $1$, respectively.

\lead{The face \(y=0\) with \(x,z>0\)}
For $z\le1$ the estimate $G(x,0)\le-.002$ gives
$\widehat f_3<-.001$. Recurrence therefore requires $z>1$,
so $B=J=1$. Positive $w$ would force $w=8+O(\epsilon)$, giving
$\widehat f_3<-9$ along the orbit. At $w=0$ the missing rates
are $-100+O(\epsilon)$ and $8+O(\epsilon)$.

\lead{The face \(w=0\) with \(x,y,z>0\)}
At $z\ge.5$, $J=1$. From a recurrent point below $.5$,
where $s<1$, the level $.5$ cannot be crossed upwards while
$A\le.01$. The lower bound in \eqref{polybar} forces $A$ to
reach $.01$ if initially smaller. Thereafter $y\ge A$ keeps
$B=0$ until $z=1.5$, so $A$ reaches $.02$ and stays above it
unless $z$ hits $1.5$ first. At such a hit $x\ge.01$.
All the weaker large-$z$ inequalities of \sect{smooth} hold by
\eqref{constrerr}, including $\widehat f_1\ge-y$ when
$z\ge2$ and $x\le.65$. Thus a hit prevents return below $.5$.
Recurrence below $.5$ consequently requires $U=1$.
In either range $\widehat f_4=8+O(\epsilon)$.

By recurrence almost everywhere, each realized boundary label
belongs to the table in \sect{fourbound}. For small enough
$\epsilon$ every missing rate differs from its entry there by less
than $.0001$, including the shift $\tau$ in the third rate.
The smallest absolute missing rate in the table is $.002$.
The signs therefore persist, and omission of any unrealized
labels can only split components. The margin for each weight in
\sect{fourbound} exceeds $.0001$ times the sum of its coordinates,
which proves \eqref{CW}.

\subsection{A uniform estimate for the polynomial return}
Fix the polynomial field and take the section of \sect{fourret}
with $0<w\le9$. We again choose $K$ from the final descent.
For $A\le.01$, $z\le.5$ and either $y\le.25$ or $w\le1$,
the triangle and the upper level $z=.5$ are preserved and
\[
 \widehat f_3=G-D+\tau+O(\epsilon),\qquad
 \widehat f_4\le-1+18D+2\epsilon .
\]
At $q/z=4$ we have $z=q/4\le a/4<.25$, so $D=0$ and
$4\epsilon z^2/a\le\epsilon/4$. By \eqref{polybar},
\[
 (\log(q/z))'\le(C_0+3)\epsilon-\tau<0
 \qquad\text{on }q/z=4 .
\]
Thus $q/z$, initially $O(e^{-cT})$, stays below $4$.
Throughout the passage the lower estimate in \eqref{polybar}
gives $(\log(q/z))'\ge D-2\tau$, so
\[
 \int_0^t D(z(v))\dd v\le cT+2\tau t+O(1),\qquad
 \log w(t)\le-.99t+.072T+O(1).
\]
Up to $T/4$ or a first hit of $y=.25$, we have
$y\le e^{-T+2.1t}$ by $\widehat f_2\le2.1$, so the hit is excluded.
Near $y=0$ we have $G+\tau+2\epsilon<0$ uniformly, so
$z<.25$ there and $w$
falls below $1$ in bounded time. The estimate on $\log w$
excludes a subsequent hit of $1$ before $A=.01$. This justifies
the restrictions used above. The first hit of $A=.01$ is finite
by \eqref{polybar} and takes at least $T/2.1-O(1)$ time, giving
\[
 z\ge q/4\ge.0025,\qquad \log w\le-.39T+O(1).
\]

Up to $z=1.5$ with $A\ge.01$ and $w\le1$, the same barrier
persists. At equality $.0025\le z<.25$, so $V=1$ and
$\widehat f_3\ge G+\tau-2\epsilon$. Either $z$ reaches $1.5$
or $A$ reaches $.02$ in bounded time by \eqref{polybar}.
In the latter case $U=V=1$ forces ascent to $z=1.5$ in bounded
time. The large-$z$ comparison carries the orbit to $z=2$.
These bounds and $\widehat f_4\le9$ preclude $w$ reaching $1$
during the ascent.

Until $w=1$ we now have $z\ge2$, $x>.005$,
$\widehat f_2\le-99$ and $6\le\widehat f_4\le9$. This interval
lasts at least $(.39T-O(1))/9$ and is finite. At its end
$\log y\le-4.29T+O(1)$ and $.6\le x\le.8$, by comparison with
$\dot x=x(.7-x-y+O(\epsilon))$.

On $y=0$ start from $.6\le x\le.8$, $2\le z\le4$, $w=1$.
While $z\ge1$, $w$ reaches $2$ in bounded time and then stays
above it unless $z$ falls below $1$ first. For $w\ge2,z\ge1$
the third rate is below $-9$, and for $z\le1$ it is below
$-.001$. Hence the crossing of $z=1/8$ is transverse with
$0<x<1$, by positivity and strict inward pointing at $x=1$.
Compactness gives an interval $K\subset(0,1)$ containing these
return values in its interior. The actual orbits return into $K$
in bounded time for all sufficiently large $T$, by continuous
dependence. Consequently
\[
 T_{\rm next}\ge4.29T-O(1).
\]
Iteration and short time translations of the open part of the
section give the required open set. This proves
Theorem~\ref{polyfour}. Together with Sections~\ref{low} and
\ref{tube} and Proposition~\ref{split}, it also completes the
proof of Theorem~\ref{main}.\qed

\section{Identical invasion rates and opposite outcomes}\label{poly}

At each vertex of a frequency triangle, one of the two missing
species grows and the other declines. We shall use this fact twice,
once with the fourth species present and once without it.
The two triangles project to the left corners of a square.
In $\mathcal S_+$ a passage along its upper side completes a circuit
during which the fifth species loses more than it gains. In
$\mathcal S_-$ the vector field points into the square there.
Neither the corners nor the recurrent motion over the center
detects this change.

\subsection{Two polynomial systems with a common projection}

Write $X=(x_1,x_2,x_3,y,z)$, $s=x_1+x_2+x_3$ and, for $s>0$,
\[
 p_i=x_i/s,\qquad Q=\sum_{i=1}^3p_i^2,\qquad R=27p_1p_2p_3 .
\]
The product $R$ lies in $[0,1]$. Its zero set is the boundary
of the frequency triangle, and its maximum is attained only at
$p_*=(1,1,1)/3$. Put
\[
 u=2R-1,\qquad v=2y-1,\qquad D=(1-u^2)(1-v^2).
\]
For cyclic orderings $(i,j,k)$ of $(1,2,3)$ define
\[
 g_i=\tfrac12(Q-p_i)+3p_jp_k-9p_1p_2p_3,\qquad
 a_i=(1+y)(p_j-p_k)+v g_i .
\]
We choose the two functions
\begin{equation}\label{tworates}
 \begin{aligned}
 F_+&=(1-y)(-u+yv/6+2z),\\
 F_-&=(1-y)\big(-u-yv(1-y)/6+2z\big)-(1-u^2)yv .
 \end{aligned}
\end{equation}
The per capita rates of $\mathcal S_\pm$ are
\begin{equation}\label{field}
\begin{aligned}
 f_i&=1-s+s^6 a_i \qquad (i=1,2,3),\\
 f_4^\pm&=-(1-s)^2+s^6 F_\pm,\\
 f_5&=-(1-s)^2+s^6(-2+3u+3D-z).
\end{aligned}
\end{equation}
Each expression multiplied by $s^6$ has degree at most six in $p$.
The substitution $s^6 p^\alpha=s^{6-|\alpha|}x^\alpha$ gives
rational polynomial rates on the whole orthant, with values
$(1,1,1,-1,-1)$ at $s=0$. The projection introduces no auxiliary
state variables.

The cyclic part of $a_i$ disappears from both $\sum_i p_i a_i$
and $\sum_i a_i$. For the other part, $2\sum_{i<j}p_ip_j=1-Q$
gives
\begin{equation}\label{ident}
 \sum_i p_i g_i=0,\qquad \sum_i g_i=1-R,\qquad
 g_i-g_j=-(1/2+3p_k)(p_i-p_j).
\end{equation}
Differentiation now gives
\begin{equation}\label{proj}
 \dot s=s(1-s),\qquad
 \dot p_i=s^6p_i a_i,\qquad
 \dot R=s^6 R(1-R)v .
\end{equation}
The last equality follows first for $R>0$ and then by continuity.
Thus the equations for $(s,R,y,z)$ close. In these coordinates
the extinction boundary at $s>0$ is given by $Ryz=0$.

For $y\ge3$ each bracket multiplied by $1-y$ in \eqref{tworates}
is at least $-1+15/6$, and the remaining term of $F_-$ is
nonpositive. For $z\ge5$ we have $-2+3u+3D-z\le-1$ since $D\le1$.
In each upper range the corresponding per capita rate is at most
$-(1-s)^2-s^6$, uniformly negative for $s\ge0$. Together with
\eqref{proj} these estimates give global existence and a compact
forward invariant set $\{s\le2,\ y\le3,\ z\le5\}$ absorbing
bounded sets. Its nested forward images intersect in the compact
global attractor of the respective system.

\subsection{The common boundary measures}\label{polybound}

Recurrence requires $s=0$ or $s=1$. At $s=0$ both $y$ and $z$
decay, leaving only the origin. Take $s=1$ for the rest of the
classification.

\lead{The fiber \(R=0\)}
On an open edge with $p_i,p_j>0$, $p_k=0$ and $(i,j,k)$ cyclic,
\[
 \frac{\mathrm d}{\mathrm dt}\log\frac{p_i}{p_j}
 =1+y-\tfrac12v(p_i-p_j)\ge1+y-|v|/2\ge1/2 .
\]
Only vertices can be recurrent. Here $u=-1$ and
$\dot z=-z(5+z)$ forces $z=0$ at recurrence. The two quotients
$F_\pm/(1-y)$ at $u=-1,z=0$ extend to the positive polynomials
\[
 \frac{2y^2-y+6}{6},\qquad
 \frac{(y+1)(2y^2-5y+6)}{6},
\]
respectively. Thus at $p=e_i$ the recurrent states are $A_i$
at $y=0$ and $B_i$ at $y=1$, with labels $\{i\}$ and $\{i,4\}$.

\lead{The side \(y=0\) with \(R>0\)}
Here $\dot R=-R(1-R)$ forces $R=1$ at recurrence. The equation
$\dot z=z(1-z)$ gives the two equilibria $C$ at $z=0$ and $E$ at
$z=1$, with labels $123$ and $1235$.

\lead{The face \(z=0\) with \(R,y>0\)}
The label is $L=1234$. At $R=1$ the functions $F_+,F_-$ factor
as $-(y-1)(y-2)$ times $(2y+3)/6$ and $(2y^2+y+3)/6$,
respectively. Write $L_1,L_2$ for the equilibria with $y=1,2$.
For $0<R<1$ the region $y\le1$ is forward invariant. A trajectory
remaining at $y\ge1$ has increasing $R$, and one entering $y<1$
cannot return to a point with $y>1$. On $y=1$ the plus field
stays on this side. The minus field points strictly down, so
the backward orbit immediately enters $y>1$, excluding recurrence
by invariance of the forward limit set.

On the open square $0<R,y<1$ introduce
\begin{equation}\label{logit}
 U=\log\frac R{1-R},\qquad V=\log\frac y{1-y},\qquad H=-\log D .
\end{equation}
Since $u=\tanh(U/2)$ and $v=\tanh(V/2)$, we have
$\dot U=v$ and $\dot H=u\dot U+v\dot V$. The term $-u$ in
$\dot V$ cancels $u\dot U$. The two choices in \eqref{tworates}
give opposite signs for the remaining terms,
\begin{equation}\label{drift}
 \dot H_+=yv^2/6,\qquad
 \dot H_-=-yv^2\left(\frac{1-y}{6}+\frac{1-u^2}{1-y}\right).
\end{equation}
Recurrence forces $H$ to be constant along the orbit. Then $v=0$
throughout and the $y$ equation gives $u=0$. Denote this projected
point by $M$. Its fiber is one periodic orbit. Indeed, $\log R$ is
strictly concave in the open triangle with unique maximum at $p_*$,
so the regular level $R=1/2$ is a smooth simple closed curve.
On it, with $y=1/2$, the cyclic field is tangent and nowhere zero.

\lead{Equality of the data}
There are eleven boundary equilibria, including the origin, and
one periodic orbit. Their point masses and the normalized time
measure on the orbit exhaust the boundary ergodic probabilities.
Both the motion and the per capita rates agree pointwise on this
finite union of compact sets. Every invariant probability on the
boundary is a convex combination of the twelve measures, by
ergodic decomposition. Thus $\mathfrak D(f^+)=\mathfrak D(f^-)$.
In particular, all three ergodic measures with label $L$ have
$r_5=1$, since $(u,D)$ equals $(1,0)$ at $L_1,L_2$ and $(0,1)$
at $M$.

\subsection{The common graph and the two boundary flows}\label{polygraph}

For $A_i,B_i$ take $(i,j,k)$ cyclic. At $e_i$ the missing base
rates are $-(1+y)+v/2$ and $1+y+v/2$. The other rows are symmetric
in the first three entries. By \eqref{resident} the table includes
the periodic orbit in the row for $L$. In the fixed species order use
\[
 w^a=(6,6,6,12,1),\qquad w^b=(1,1,1,1,2).
\]
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llrrrrrcr@{}}
\toprule
 & Residents & $r_i$ & $r_j$ & $r_k$ & $r_4$ & $r_5$ & $w$ & $w\cdot r$\\
\midrule
$O$ & $\varnothing$ &1&1&1&$-1$&$-1$&$w^a$&5\\
$A_i$ & $\{i\}$ &0&$-3/2$&$1/2$&1&$-5$&$w^a$&1\\
$B_i$ & $\{i,4\}$ &0&$-3/2$&$5/2$&0&$-5$&$w^a$&1\\
$C$ & $123$ &0&0&0&$-1$&1&$w^b$&1\\
$L$ & $1234$ &0&0&0&0&1&$w^b$&2\\
$E$ & $1235$ &0&0&0&1&0&$w^b$&1\\
\bottomrule
\end{tabular}
\end{center}

Write $\A=\{A_1,A_2,A_3\}$ and $\B=\{B_1,B_2,B_3\}$, identifying
the equilibria with their labels. Each triple gives a directed
triangle $i\to k$. The edges between them are $A_i\to B_i,B_k$.
At each vertex the two missing base species have opposite signs.
This excludes edges in either direction between the triangles and
$C,L,E$. The remaining edges are $O\to A_i$, $O\to C$ and
$L\to C\to E$. There are ten labels, eighteen edges and six SCCs,
with $\B$ and $\{E\}$ terminal. The last column proves \eqref{CW}
for both systems.

There is no single weight that works on the entire boundary of
either system. Indeed the common invariant probability
\begin{equation}\label{mixture}
 \nu_*=\frac35\delta_C+\frac{2}{15}\sum_{i=1}^3\delta_{A_i}
 \quad\text{has}\quad
 r(\nu_*)=(-2/15,-2/15,-2/15,-1/5,-7/5)\ll0 .
\end{equation}
Whether we can use $w^a$ and $w^b$ separately depends on the
passages between the communities.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 n/.style={draw=teal,fill=pale,minimum width=.78cm,minimum height=.53cm,rounded corners=2pt,inner sep=2pt},
 a/.style={-{Stealth[length=2mm]},line width=.75pt,draw=ink},
 m/.style={a,draw=rust,dashed},
 t/.style={font=\small\bfseries,text=ink}]
 \node[t] at (2,2.95) {Invasion graph};
 \node[n] (o) at (0,1.1) {$O$};
 \node[n] (a) at (2,2.2) {$\A$};
 \node[n] (b) at (4,2.2) {$\B$};
 \node[n] (c) at (2,1.1) {$C$};
 \node[n] (e) at (4,1.1) {$E$};
 \node[n] (l) at (2,0) {$L$};
 \draw[a](o)--(a); \draw[a](o)--(c); \draw[a](a)--(b);
 \draw[a](l)--(c); \draw[a](c)--(e);
 \foreach \off/\name/\sign in {5.9/P/+,11.4/N/-}{
  \begin{scope}[xshift=\off cm]
   \node[t] at (1.9,2.95) {Projection of $\mathcal S_{\sign}$};
   \node[n] (A\name) at (0,0) {$A$};
   \node[n] (B\name) at (0,2.2) {$B$};
   \node[n] (L\name) at (3.8,2.2) {$L_1$};
   \node[n] (C\name) at (3.8,0) {$C$};
   \node[n] at (1.9,1.1) {$M$};
   \draw[a](A\name)--(B\name); \draw[a](L\name)--(C\name);
   \draw[m](C\name)--(A\name);
  \end{scope}
 }
 \draw[m](BP)--(LP);
 \draw[teal,dotted](BN)--(LN);
 \foreach \x in {12.1,12.7,13.3,13.9,14.5}{
  \draw[a,draw=rust](\x,2.2)--(\x,1.71);
 }
\end{tikzpicture}
\caption{The common graph after contraction and the two flows in
$(R,y)$ at $s=1,z=0$. Each of $A,B$ represents the full
boundary of a frequency triangle. Dashed passages have no graph
edge. The short arrows show the inward component at $y=1$.}
\label{squarefigure}
\end{figure}

In Figure~\ref{squarefigure}, $A=(0,0)$, $B=(0,1)$,
$L_1=(1,1)$ and $C=(1,0)$ in $(R,y)$. On the top side of
$\mathcal S_+$, $\dot R=R(1-R)$ carries the orbit from the $B$
fiber to $L_1$. On the bottom, $\dot R=-R(1-R)$ carries it from
$C$ to the $A$ fiber in both systems. Neither transition is a
graph edge. In $\mathcal S_-$ the open upper side has
$\dot y=-(1-u^2)<0$ and the circuit is broken.

\subsection{Exponential extinction on an open set}\label{plusdecay}

Consider $\mathcal S_+$ with $s>0$, $0<R,y<1$ and $z>0$.
These inequalities persist at finite times by \eqref{proj} and
comparison at $y=1$, where $\dot y=-(1-s)^2\le0$. Now
\[
 \dot U=s^6v,\qquad
 \dot V=s^6(-u+yv/6+2z)-W,\qquad
 \dot H=s^6(yv^2/6+2vz)-vW,\qquad W=\frac{(1-s)^2}{1-y}.
\]
Adding $3\dot V$ to the logarithmic growth rate of $z$ cancels
the term $3s^6u$. The factor $e^{3V}$, however, vanishes as
$y\to0$. Multiplication by $e^{3H}$ compensates for this loss.
Put
\begin{equation}\label{certificate}
 P=z\exp(3H+3V)=\frac{z}{(1-u^2)^3(1-v)^6},\qquad z\le64P .
\end{equation}
Direct differentiation gives
\begin{equation}\label{logcontrol}
 \begin{aligned}
 (\log P)'&=s^6 b-(1-s)^2-3(1+v)W,\\
 b&=-2+3D+\tfrac12yv(1+v)+(5+6v)z\le-1+3D+11z .
 \end{aligned}
\end{equation}
All derivatives in this construction are in population time.

Take the open set of initial states
\begin{equation}\label{region}
 \begin{gathered}
 X\gg0,\qquad .99<s<1.01,\qquad 0<R<1,\qquad 0<y<1,\\
 D<1/16,\qquad P<1/8192,\qquad W<1/64 .
 \end{gathered}
\end{equation}
For example, the positive state
\begin{equation}\label{initial}
 X(0)=\left(\frac16,\frac16,\frac23,\frac1{64},\frac1{1024}\right)
\end{equation}
has $s=1$, $R=1/2$, $D=63/1024$ and $P=2^{-10}(32/63)^6$.
Thus \eqref{region} is nonempty.

The interval for $s$ is invariant. Up to a first hit of $D=1/8$
or $P=1/8192$, we have $z\le1/128$ and $b\le-69/128$. Hence
\begin{align*}
 (\log P)'&\le-(.99)^6\,69/128<-1/2,\\
 \dot W&=W(-2s+y\dot V)
 \le W\left(-1.98+\tfrac54(1+1/6+1/64)\right)\le-W/2,\\
 \dot H&\ge-\tfrac52 z-W .
\end{align*}
The equation for $W$ holds also at $s=1$. Integrating gives
\begin{equation}\label{est}
 z(t)\le64P(0)e^{-t/2},\qquad
 D(t)\le D(0)\exp\left(\int_0^t(\tfrac52 z+W)\dd\tau\right)
 \le D(0)e^{9/128}<1/8 .
\end{equation}
Indeed $\int_0^t z\dd\tau\le1/64$ and
$\int_0^t W\dd\tau\le1/32$. Neither threshold can be reached.
For \eqref{initial} the prefactor in the first bound is
$(32/63)^6/16$.

In fact $D(t)\to0$ throughout this open set.
The sum of $H$ and the integral in \eqref{est} is nondecreasing,
so $H$ has a finite or infinite limit. A finite limit would put
the projected $\omega$-limit set in the open square at $s=1,z=0$
with $H$ constant. By \eqref{drift} its only possible point is
$M$, where $D=1$. This contradicts \eqref{est}.

\subsection{Permanence from the order of the boundary orbits}\label{minusorder}

For $\mathcal S_-$, equation \eqref{proj} puts $K_+$ of
Lemma~\ref{repel} in $s=1$. Take $Y=\Gamma_0\cap\{s=1\}$.
In this set $Ryz=0$. Use the full fibers of the following
projected equilibria as blocks, in the indicated order,
\begin{equation}\label{minusblocks}
 L_1,\quad C,\quad E,\quad A,\quad B,\quad L_2,\quad M .
\end{equation}
The fibers at $A$ and $B$ contain the directed edges as well as
their vertices. The fiber at $M$ is the periodic orbit. The other
four fibers are singletons. The weights in \sect{polygraph} work
on the ergodic measures in each block. It remains to verify the
order of the limit sets of bounded complete orbits in projection.

\lead{The lower and vertical sides}
At $R=0$, boundedness in the past forces $z=0$ and $y\le1$
by the scalar equations in \sect{polybound}. The only nonconstant
projected orbit there is $A\to B$. At $y=0,R=1$ the logistic
equation gives $C\to E$. If $y=0$ and $0<R<1$, then $R$
decreases from one to zero. The past limit set contains $C$ or
$E$ by invariance and the logistic equation at $R=1$.
Since the growth rate of $z$ is eventually negative and bounded
away from zero, the future limit is $A$. At $z=0,R=1$ the
factorization of $F_-$ gives $L_1\to C$ and $L_1\to L_2$.

\lead{The open square}
Let $z=0$, $0<R<1$ and $y>0$. If $y\ge1$ at any time, then
$y>1$ at all earlier times since the field points down at $y=1$.
Then $\dot U=v\ge1$ implies $R\to0$ backwards. Eventually in the
past $u<-1/2$, so \eqref{tworates} gives
$\dot y\le-y(y-1)/2$, contrary to backward boundedness.
Thus $0<y<1$ for the entire orbit. By \eqref{drift}, $H$ decreases
and its sublevel sets are compact in the open square. The future
limit is $M$, the only invariant set in $\dot H=0$. For a
nonconstant projection the past limit excludes $M$ since $H$ is
then bounded away from zero in backward time. That limit set is
compact and invariant. Following any of its points forward gives
an equilibrium in the limit by the classification just proved,
necessarily earlier than $M$.

By compactness, projection commutes with taking either limit set
on $Y$. Thus \eqref{minusblocks} satisfies Lemma~\ref{repel}.
This proves permanence and completes the proof of
Theorem~\ref{paired}.\qed

\subsection{The circuit and the two terminal components}\label{projected}

Return to $\mathcal S_+$. Let $\mathcal T$ be the inverse
image at $s=1,z=0$ of the four sides of the unit square in
$(R,y)$. All its orbits are bounded and complete, so
$\mathcal T\subset\Gamma_0$. The following result distinguishes
the part of the boundary approached by the positive solutions
from the chain component containing it.

\begin{proposition}\label{merger}
For every orbit of $\mathcal S_+$ starting in \eqref{region},
the $\omega$-limit set lies in $\mathcal T$ and projects onto the
entire square boundary. It contains the two directed boundary
cycles of the frequency triangles and the equilibria $C,L_1$. The set $\mathcal T$ is internally chain
transitive but is not isolated. Its chain component in $\Gamma_0$
is isolated and carries ergodic measures from exactly five of
the six SCCs, including both terminal ones.
\end{proposition}

\lead{Passage times}
By \eqref{est}, $s\to1$ and $D\to0$, the limit set lies in
$\mathcal T$ and $|U|+|V|\to\infty$. The four quadrants of the
$(U,V)$ plane correspond to $A,B,L_1,C$ in clockwise order.
At a crossing $U=0$, $V=-h<0$ we have $\dot U<0$. We claim
that these crossings recur, with the following estimates from one
crossing to the next. The velocities in the table are their
limiting values at the corners.
\begin{equation}\label{cornertimes}
\begin{array}{c|cc|rrr|c}
 &\operatorname{sgn}U&\operatorname{sgn}V&\dot U&\dot V&
 (\log z)'&\text{time in quadrant}\\ \hline
 A   &-&-&-1&1&-5&h+O(1)\\
 B   &-&+&1&7/6&-5&h+O(1)\\
 L_1 &+&+&1&-5/6&1&7h/5+O(1)\\
 C   &+&-&-1&-1&1&7h/5+O(1)
\end{array}
\qquad h_{\rm next}=\tfrac75h+O(1).
\end{equation}

Fix a sufficiently large $K$. At late times the orbit avoids
the intersection of the strips $|U|\le K$ and $|V|\le K$.
In the first strip $\dot U$ has the sign of $V$, and in the
second $\dot V$ has the sign of $-U$ since $|yv/6|\le1/6$.
The respective speeds are at least $1/2$. Outside both strips,
the signs in \eqref{cornertimes} hold for the two velocities and
both speeds exceed $1/2$. One coordinate moves toward the next
strip and the other moves away from the preceding one. Hence
every strip is crossed in bounded time and the indicated order
repeats indefinitely.

Off the strips, the error in each of the three rates in the table
is bounded by a constant times
\[
 e^{-|U|}+e^{-|V|}+|s-1|+z+W .
\]
The first two terms have bounded integrals over a visit by
monotonicity and the speed bounds. The last three are integrable
on the whole tail by \eqref{proj} and the estimates in
\sect{plusdecay}. The rates are bounded on the strip crossings.
Thus each integrated error is $O(1)$ even on a partial visit.
Starting at $(0,-h)$, the next three axis crossings are therefore
\[
 (-h+O(1),0),\qquad (0,7h/6+O(1)),\qquad (7h/5+O(1),0).
\]
This proves \eqref{cornertimes}. In particular $h\to\infty$.
The crossings project in the limit to the midpoints of the four
sides, and invariance supplies each entire side and its endpoints.
In \sect{consequences} we use the same calculation to obtain the
extreme logarithmic growth rates during extinction.

\lead{Lifting the sides}
Choose a point of the full limit set over the open bottom side.
Its forward limit is in the $A$ triangle and contains a vertex,
since every open edge converges to a vertex. At that vertex one
missing frequency has positive per capita growth rate $1/2$.
This frequency is positive along the chosen orbit since $R>0$. Visits tending
to the vertex must therefore be followed by exits from a small
fixed neighborhood. The times to exit diverge by continuous
dependence. A limiting exit in the triangle boundary has its entire
past in the closed neighborhood, so it lies on the outgoing edge.
Invariance adds that edge and its other endpoint. Iteration gives
the entire triangle. On the top side use reversed time and the
missing rate $-3/2$ at each $B_i$ to obtain the entire $B$ triangle.
The two right corners have unique lifts.

\lead{Chains on the four sides}
In $\Gamma_0$ an $(\varepsilon,T)$-chain from $a$ to $b$ consists
of points $a=q_0,\ldots,q_m=b$, $m\ge1$, and times $t_j\ge T$
with $\|\phi_{t_j}q_j-q_{j+1}\|<\varepsilon$ for $0\le j<m$.
Mutual reachability for every $\varepsilon,T>0$ defines the
chain components on the chain recurrent set. A set is internally
chain transitive if such chains between its points can be chosen
within it.

At $p=e_i$ the left side connects $A_i$ to $B_i$.
At $p=p_*$ the right side connects $L_1$ to $C$.
Every orbit over an open horizontal side has a vertex or a
right corner in each of its two limit sets. The same is true
over the left side, where $y$ increases from zero to one.
A chain can wait at a vertex in the past limit, jump to a point
far back on the orbit, and follow it to within $\varepsilon$ of
a vertex in the future limit. It can also stop at any prescribed
intermediate point by choosing the first jump sufficiently far
back. The directed edges within the two triangles and the four
sides complete the circuit. This proves internal chain
transitivity of $\mathcal T$.

\lead{Complete orbits above the lower side}
The terminal component $\B$ is already represented in $\mathcal T$. The other, $\{E\}$, has $z=1$ and lies outside
$\mathcal T$. To connect it to $\mathcal T$, fix a frequency orbit on $s=1,y=0$
with $0<R(0)<1$. It is independent of $z$, and $R$ goes from
$1$ to $0$. Since $D=0$, the remaining equation is
\[
 \dot z=z(a(t)-z),\qquad a(t)=-2+3u(t),\qquad
 F(t)=\int_0^t a(q)\dd q .
\]
The limits of $a$ at $-\infty,+\infty$ are $1,-5$ respectively.
Thus $e^F$ is bounded and integrable on $\R$. Integrating
$(e^F/z)'=e^F$ gives all positive complete solutions
\begin{equation}\label{family}
 z_b(t)=\frac{e^{F(t)}}{b+\int_{-\infty}^t e^{F(q)}\dd q},
 \qquad b\ge0 .
\end{equation}
A negative $b$ would violate positivity far back in time.
All solutions tend to zero forward. For $b>0$ the backward
limit is also zero. For $b=0$ the ratio tends to $1$ at
$-\infty$ by l'H\^opital's rule.

In particular $z_0$ supplies a connection from $E$ to the
$A$ triangle. Conversely the logistic equation for $z$ at
$R=1,y=0$ connects $C$ to $E$. Hence $E$ lies in the same
boundary chain component as $\mathcal T$, as do all the orbits with
$b>0$, which come from $C$. Since
$\sup_t z_b(t)\le\|e^F\|_\infty/b\to0$ as $b\to\infty$,
these complete orbits lie arbitrarily close to $\mathcal T$ while
remaining disjoint from it. Thus $\mathcal T$ is not isolated.

\subsection{Isolation of the full chain component}\label{isolation}

Write $\mathcal C$ for the chain component of $\mathcal T$ in
$\Gamma_0$. For $0<\delta<1$ put
\[
 N_\delta=\{X\in\Gamma_0:|s-1|\le\delta,\ y\le3/2,\ D\le1/2\}.
\]
Let $\operatorname{Inv}(N_\delta)$ be the union of complete orbits
in $N_\delta$. For all sufficiently small $\delta$ we claim
\begin{equation}\label{isolate}
 \mathcal C=\operatorname{Inv}(N_\delta)
 =\mathcal T\cup\{X\in\Gamma_0:s=1,\ y=0\}
 \subset\operatorname{int}_{\Gamma_0}N_\delta .
\end{equation}

\lead{Restrictions on chains}
Suppose a compact set in $\Gamma_0$ maps into its relative
interior for every time in $[1,2]$. By compactness these images
are uniformly separated from its complement. The same holds at
every time at least one by decomposing it into intervals of lengths
in $[1,2]$. Sufficiently small chains with travel times at least
one cannot escape. This applies to every band $|s-1|\le\delta$
by \eqref{proj}, so $\mathcal C$ lies in $s=1$.

Within a small band we may impose $D\le1/2$ as well. First set
$s=1$. The condition $D\le0$ persists since $R=0,1$ and $y=0,1$
are invariant there, as is $y>1$. If $0<D\le1/2$, then $z=0$
on the boundary and \eqref{drift} shows that $D$ decreases
strictly over every positive time interval. Indeed, equality
throughout an interval would force $v=u=0$ and $D=1$.
Thus $D(t)<1/2$ for $1\le t\le2$. Compactness and continuous
dependence give this strict inequality uniformly for starting
points in $\Gamma_0$ with $D\le1/2$ and $|s-1|\le\delta$ for
small $\delta$. This time interval is important because $\dot D$
alone can vanish at $D=1/2$.

At $s=1,R=0$ bounded completeness requires $y\le1$.
At $s=1,R>0,y>1$ we have $z=0$, $y>1$ persists and $R\to1$.
Once $R\ge7/8$, the bound $-u+yv/6\le-1/4$ for $1<y\le3/2$
gives $\dot y\ge y(y-1)/4$ in this range. The orbit therefore
enters the region
\[
 \{X\in\Gamma_0:|s-1|\le\delta,\ R\ge7/8,\ y\ge3/2\}.
\]
Here $z=0$, $\dot R>0$ at $R=7/8$ and $\dot y>0$ at $y=3/2$
for small $\delta$. This region traps chains and is disjoint
from $\mathcal T$. By invariance of chain components this excludes
$y>1$ from $\mathcal C$. We have proved
$\mathcal C\subset\operatorname{Inv}(N_\delta)$.

\lead{Complete orbits in the neighborhood}
Completeness in the band forces $s=1$. The preceding argument
excludes $y>1$ since such an orbit must eventually exceed $3/2$.
An orbit with $0<R,y<1$ would have $z=0$ and $D$ decreasing,
with backward limit in $(0,1/2]$. Its past limit set would have
constant $D$ in this range, contradicting \eqref{drift}.
Thus for $y>0$ only the sides at $z=0$ remain. For $y=0$,
bounded completeness gives $z=0$ at $R=0$ and $0\le z\le1$
at $R=1$. For $0<R<1$ the possibilities are $z=0$ and
\eqref{family}. All these orbits belong to $\mathcal C$ by
\sect{projected}, and all three bounds defining $N_\delta$ hold
strictly on them. This proves \eqref{isolate}. The only SCC
without a representative is $\{O\}$, excluded by $s=1$.
This proves Proposition~\ref{merger}.\qed

The component still has an outgoing orbit. At $s=1,R=1,z=0$
the interval $1<y<2$ connects $L_1$ to $L_2$. Thus even the
single label $L$ represents equilibria on opposite sides of the
isolating neighborhood. The common rate vector at those equilibria
does not record the connection.

\section{Permanence and the splitting of a connection}\label{sensitivity}

Return to the competitive system \eqref{mat}. By \sect{bary},
its numerical invasion rates at the origin and on the axes
determine the dynamics up to rescaling. We vary their magnitudes
while keeping their signs fixed.
In the return of \sect{tube}, two small quantities compete near $Q$.
The fifth species must grow from a very low frequency before the
instability along the $14$ edge carries the orbit away. The connection
from $P$ puts the orbit close enough to the stable manifold of $Q$
for species five to win. We now vary the matrix and measure how far
this connection misses its target.

Denote the matrices in \eqref{mat} by $B^0,A^0$. Keep $b=\one$ and
put $A_{ij}=B_{jj}-B_{ij}$ for each nearby $B$. The column constants
cancel in the payoff differences, so the frequencies still satisfy
\eqref{rep} in time $\dd\sigma=N\dd t$. The equation
$\dot N=N(1-Np^{\mathsf T}Bp)$ gives eventual upper and positive
lower bounds for $N$, uniform over these matrices. Thus permanence
can be tested on the frequency simplex.

\begin{theorem}[Local dichotomy]\label{dichotomy}
There are a neighborhood $\mathcal U$ of $B^0$ and a smooth function
$\Delta_0:\mathcal U\to\R$ with
\[
 \Delta_0(B^0)=0,\qquad \partial_{B_{42}}\Delta_0(B^0)\ne0
\]
such that every $B\in\mathcal U$ is strictly positive, has the same
invasion graph and satisfies \eqref{CW} with the same weights as $B^0$.
In this neighborhood the system is permanent if and only if
$\Delta_0(B)\ne0$. On $\Delta_0=0$, permanence fails on a nonempty
open set of positive initial conditions.

In particular, $B^0+tE_{42}$ gives permanence for all sufficiently
small nonzero $t$ of either sign, where $E_{ij}$ denotes a matrix
unit. Every sufficiently small perturbation confined to the fifth
column preserves nonpermanence.
\end{theorem}

The graph and weight assertions follow at once from the strict
determinant, sign and weight tests of \sect{ex}. For the dynamical
assertions we first work in $z=p_5=0$, where the splitting can be
measured. We then allow $z>0$. When the connection splits, the main
issue is to exclude repeated returns close to $P$ by \emph{any}
positive orbit that stays near the boundary.

\subsection{The displacement on a section}

Write $P=P(A)$ and $Q=Q(A)$ for the equilibria with supports $123$
and $14$, and retain $y=p_4$ and $D=p_2+p_3$. In $z=0$ the unstable
manifold of $P$ has a single branch entering $y>0$, and the stable
space at $P$ is a plane. At $Q$ the $14$ edge is
unstable and the two remaining eigenvalues have negative real
parts. These properties persist by the spectra in \sect{tube}.
We apply the parameter-dependent stable manifold theorem
\cite[Theorem~9.6]{Teschl} to the smooth extension of the vector
field in the affine space $z=0$, $\sum_i p_i=1$.

The stable space at $Q$ is transverse to the $14$ edge. Hence the
local stable manifold in this face is a graph
$p_1=\Phi_A(p_2,p_3)$. Fix $\delta_Q>0$ small and follow the
branch from $P$ to $D=\delta_Q$ near $Q$. The crossing is transverse
at $A^0$ by \eqref{PQ}, so it continues smoothly. At this crossing
define
\[
 \Delta_0(B)=p_1-\Phi_A(p_2,p_3).
\]
Vanishing of the displacement gives a connection from $P$ to $Q$.
The fifth column does not enter the equations on $z=0$, which
already explains its special role.

\lead{Transversality in a single entry}
Vary $A$ along $A^0+\theta E_{42}$. The equilibria stay fixed
because species four is absent at $P$ and species two is absent at
$Q$. Use
\[
 r=3D/2,\qquad U=(p_1-1/3,p_2-p_3)^{\mathsf T}.
\]
At $\theta=0$ the connection is $U=0$, $r'=-r(1-r)/25$. Since
$U'$ vanishes along this line, its $r$ derivative also vanishes
there. Thus the transverse variation $V=\partial_\theta U|_{\theta=0}$
satisfies a closed equation. Differentiating \eqref{rep} gives
\begin{equation}\label{vary}
 V'=(J_0+rJ_1)V-\tfrac{2}{27}r(1-r)(1,0)^{\mathsf T},
\end{equation}
where
\[
 J_0=\begin{pmatrix}1/300&-313/900\\0&-1/25\end{pmatrix},
 \qquad
 J_1=\begin{pmatrix}-13/150&22/225\\3/4&-13/300\end{pmatrix}.
\]

If the displacement had zero derivative, \eqref{vary} would admit
a bounded solution on the whole real line. Indeed, take the section
crossing as time zero on the unstable branch. Replace its first
coordinate by $\Phi_A(p_2,p_3)$, adjusting $y$ to keep the sum one.
The resulting point lies on the moving stable manifold, and the two
curves of section points would agree to first order. Their variations
would then join at zero. On the unstable manifold in backward time,
and on the stable manifold in forward time, the variations are
bounded. To see this in local coordinates centered at the endpoint,
the linear part tends to an exponentially stable matrix in the
indicated time direction and the parameter forcing is bounded.
The intervening finite orbit segments preserve boundedness.

We rule out this bounded solution by computing moments of an
adjoint solution. Let $\psi\ne0$ solve
$\psi'=-(J_0+rJ_1)^{\mathsf T}\psi$ and decay at $+\infty$.
For existence, append $r'=-r(1-r)/25$ to this equation. At
$(r,\psi)=(0,0)$ the stable space contains the $r$ axis and one
direction in $\psi$, since $-J_0^{\mathsf T}$ has one negative
eigenvalue. The local stable manifold therefore has a one-dimensional
fiber over each small positive $r$. Choose a nonzero point in that
fiber and continue along the connection. At $-\infty$ every
adjoint solution decays exponentially, since $J_0+J_1$ has both
eigenvalues in the left half-plane.

Put $m_j=\int_{\R}r^j\psi\dd\sigma$ for $j\ge1$. Integrating
$(\psi^{\mathsf T}V)'$ for a bounded $V$ would give
$(m_1-m_2)_1=0$. On the other hand, integration of $(r^j\psi)'$
gives
\begin{equation}\label{adjointmom}
 (J_0^{\mathsf T}+jI/25)m_j+
 (J_1^{\mathsf T}-jI/25)m_{j+1}=0 .
\end{equation}
The coefficient of $m_{j+1}$ in \eqref{adjointmom} is invertible
for every positive integer $j$
because $25J_1$ has eigenvalues $31/6$ and $-101/12$. The first
step of the recurrence reads
\[
 m_2=\begin{pmatrix}463/113&0\\215/339&0\end{pmatrix}m_1 .
\]
Hence $(m_1)_1=0$, which forces $m_2=0$ and then $m_j=0$ for
all $j\ge2$. The finite vector measure obtained by pushing
$r^2\psi\dd\sigma$ forward under $r$ annihilates every polynomial
on $[0,1]$. By density it vanishes. Since $r$ decreases strictly
from one to zero, $\psi$ must vanish as well. This contradiction
proves transversality. Increasing $B_{42}$ decreases $A_{42}$ by
the same amount, so the implicit function theorem gives the claimed
hypersurface even in the slice with all diagonal entries fixed at two.

\subsection{The return on the hypersurface}\label{intact}

The two straight segments in \eqref{PQ} and \eqref{QZ} need not
survive a change of matrix. We measure the incoming error at $Q$
relative to the moving stable manifold and the outgoing error at
$P$ relative to its moving unstable curve. Write $\epsilon_A=\|A-A^0\|$.
All asymptotics in this subsection hold along arbitrary sequences
with $\epsilon_A\to0$, $\Delta_0(B)=0$ and $K\to\infty$.

Near $P$, use $p_1,p_2,y,z$ as coordinates. Subtract from $(p_1,p_2)$
its value at the same $y$ on the unstable curve in $z=0$, and
denote the difference by $\eta$. In a fixed equivalent Euclidean
norm, for all nearby matrices,
\begin{equation}\label{ppert}
 (\|\eta\|)'\le-.08\|\eta\|+Cz,\qquad
 g_4\ge.03,\qquad g_5\le-.27 .
\end{equation}
Here and below norm derivatives may be taken from above on the
right. At $A^0$ the stable linearization at $P$ is conjugate to
a rotation generator minus $I/12$. Invariance eliminates the
constant term at $\eta=z=0$. The bounds follow by continuity
on a sufficiently small fixed neighborhood.

Start on the section
\begin{equation}\label{psection}
 y=\rho,\qquad z=e^{-K},\qquad \|\eta\|\le e^{-K/4},
\end{equation}
with $\rho>0$ fixed and small. The bounded flight to $D=\delta_Q$
changes $\log z$ by $O(1)$. By smooth dependence, the first four
coordinates are within $O(e^{-K/4})$ of the connection there.
For the next passage put
\[
 \xi=p_1+z/3-\Phi_A(p_2,p_3).
\]
For $D,z,|\xi|$ sufficiently small,
\begin{equation}\label{xiest}
 \begin{aligned}
 (|\xi|)'&\le .004|\xi|+C(\epsilon_A+D)z,\\
 g_2,g_3&\le-.038,\qquad .018\le g_5\le.022 .
 \end{aligned}
\end{equation}
Indeed the derivative of the $\xi$ equation in $\xi$ at $Q(A^0)$
is $1/300$. At $\xi=0$ its right hand side vanishes both for $z=0$
by invariance and for $(A,D)=(A^0,0)$ by \eqref{QZ}. Factoring
out $z$ and applying the mean value theorem gives the stated error.

Up to the first exit, with $t$ denoting elapsed frequency time,
$D(t)\le\delta_Q e^{-.038t}$ and $z(t)\le Ce^{-K+.022t}$.
In the integral of the term $\epsilon_A z$ we use instead
$z(v)\le z(t)e^{-.018(t-v)}$ for $v\le t$. Integrating \eqref{xiest} gives
\[
 |\xi(t)|\le Ce^{.004t}(e^{-K/4}+e^{-K})+C\epsilon_A z(t).
\]
The time to a fixed small level $z=\alpha$ is at most
$(K+O(1))/.018$ as long as the estimates hold. Since
$.004/.018<1/4$, the first term stays exponentially small. Hence
the level is reached before any other exit, and the exit point
converges to the point of \eqref{QZ} at $z=\alpha$. The integrals
of $D,z,|\xi|$ are bounded. With $H=50K$, integrating the rates
at $Q$ with errors $O(\epsilon_A+D+z+|\xi|)$ gives
\[
 t_Q=H+o(H),\qquad \log p_i=-.04H+o(H)\quad(i=2,3).
\]
Both frequencies were bounded away from zero at $D=\delta_Q$.

The remainder of the return uses strict inequalities from
Sections~\ref{RPS} and~\ref{finish}. We give the error estimates
that allow the matrix to vary. The bounded flight towards $Z=e_5$
and the separated growth rates $1,.9$ there give a visit of length
$.04H+o(H)$, with the coefficients in \eqref{Zexit} and errors
$o(H)$. In \eqref{div} the extra error is $O(\epsilon_A)$.
Consequently the lower bound for $(\log R)'$ on $R\le1/2$ and
the decay of $z$ persist up to the same stopping levels. On every
initial subinterval the estimate $\int M\dd\sigma=o(H)$ still
holds. Indeed, a violating sequence would have lengths comparable
to $H$. Its limiting empirical measure is invariant under the
field at $A^0$ by convergence of the flows on bounded time
intervals, and is supported on the three vertices as in
\sect{RPS}. The errors in the integrated logarithms are therefore
$o(H)$, including the $O(\epsilon_A H)$ change of coefficients.
The same bound $\log y\le-.00296H+o(H)$ excludes a hit of
$y=e^{-.001H}$. At $R=1/2$ we recover \eqref{lossY} and
\eqref{lossZ} to order $o(H)$.

A bounded flight now brings the orbit into the neighborhood in
\eqref{ppert}. There $z$ decays faster than the contraction rate
$.08$, so
$\|\eta(t)\|\le Ce^{-.08t}(\|\eta(0)\|+z(0))$.
This keeps the orbit in the neighborhood until $y=\rho$. The
integrals of $\|\eta\|,y,z$ are bounded, using backward comparison
for $y$. The visit lasts $.01104H/.04+o(H)=.276H+o(H)$ and ends with
\[
 K_{\rm new}=-\log z_{\rm new}=.0818H+o(H),\qquad
 \|\eta_{\rm new}\|\le\exp(-.02208H+o(H)).
\]
Since $.0818\cdot50=4.09$ and $.02208>.0818/4$, the section
condition \eqref{psection} is restored with $K_{\rm new}\ge4K$.
These strict inequalities hold for all sufficiently close matrices
on the hypersurface and all sufficiently large $K$, since a
failure would give a sequence contradicting the joint limit.
Iteration gives arbitrarily late returns with $z\to0$. Taking
strict inequalities on the section, short time translates and
arbitrary positive initial mass gives the asserted open set.

\subsection{A single exceptional boundary measure}

We turn to the case $\Delta_0(B)\ne0$. One choice of weights
gives a positive mean growth rate for every ergodic probability
on the frequency boundary except the point mass at $P$. Set
\[
 w=(25,20,11,10,95)^{\mathsf T},\qquad
 h=w^{\mathsf T}g,\qquad W=-\sum_i w_i\log p_i .
\]
On the interior $W'=-h$ and $W\ge0$. At $A^0$ the table in
\sect{table} gives $h\ge11/100$ at every boundary equilibrium
of the simplex except $P$, where $h=-1591/60$.
These signs persist.

For an ergodic probability $\mu$ on the frequency boundary,
the barycenter $\bar p$ has the resident set of $\mu$.
Equation~\eqref{resident} gives $(A\bar p)_i=\int M\dd\mu$ for
residents. Multiplication by $\bar p_i$ and summation show that
$\int M\dd\mu=\bar p^{\mathsf T}A\bar p$. Hence $\bar p$ is an
equilibrium and $\int h\dd\mu=h(\bar p)$. The corresponding
population equilibrium is $\bar p/(\bar p^{\mathsf T}B\bar p)$,
so the enumeration in \sect{ex} is exhaustive. Moreover, on the
open $123$ face,
\[
 \left(\sum_{i=1}^3 P_i\log p_i\right)'
 =-(p-P)^{\mathsf T}A(p-P)>0\qquad(p\ne P).
\]
The quadratic form on the right equals $\|p-P\|_2^2/4$ at $A^0$
on the tangent plane and remains positive definite. By recurrence
$\delta_P$ is the only ergodic probability with resident set $123$.

It follows that for any open neighborhood $U$ of $P$ there are
$\epsilon>0$, $T<\infty$ and $c_*>0$ such that every positive
orbit segment of length $t\ge T$ contained in
\[
 \{p:\min_i p_i\le\epsilon\}\setminus U
\]
has mean $h$ at least $c_*$. Choose $c_*$ below the minimum of
$h$ at the other boundary equilibria. A violating sequence with
$\epsilon\downarrow0$ and $t\to\infty$ would produce an invariant
probability on the boundary outside $U$ with mean at most $c_*$,
contrary to ergodic decomposition. Thus a positive orbit avoiding
$U$ must eventually reach $\min_i p_i>\epsilon$, since otherwise
$W$ would become negative.

It remains to control visits to $U$. We will find a region on
a section near $e_3$ with two properties. Every sufficiently close
approach to $P$ leads to this region. From there an orbit stays
away from $P$ until it reaches a compact subset of the interior.

\subsection{A cone of logarithmic coordinates near the vertices}

Put $L_i=-\log p_i$. On the section $p_1=\delta$ near $e_3$,
with $p_1$ increasing and $p_4,p_5\le\delta$, write
\[
 a=L_2,\qquad b=L_4,\qquad c=L_5 .
\]
Here $\delta>0$ is fixed and sufficiently small, and $b$ is a local
scalar coordinate. The two routes below differ at $e_4$.
Species three may recover directly, or species five may first
become abundant.
\begin{center}
\begin{tikzpicture}[n/.style={rounded corners=2pt,draw=teal,fill=pale,minimum width=1.26cm,minimum height=.61cm},
 a/.style={-{Stealth[length=2mm]},draw=ink,line width=.7pt}]
 \node[n](a) at (0,0) {$e_1$};
 \node[n](b) at (2.65,0) {$e_2$};
 \node[n](d) at (5.3,0) {$e_4$};
 \node[n](e) at (8,-1) {$e_5$};
 \node[n](c) at (10.7,0) {$e_3$};
 \draw[a](a)--(b); \draw[a](b)--(d); \draw[a](d)--(c);
 \draw[a,draw=rust](d)--(e); \draw[a,draw=rust](e)--(c);
 \draw[a](c) to[bend right=11] (a);
\end{tikzpicture}
\end{center}

\begin{lemma}\label{lem:cone}
There is an $a_0$ uniform for all $A$ sufficiently close to $A^0$
such that every positive point on this section with
$a\ge a_0$ and $b\le a/5$ returns with
\[
 a'>.64a,\qquad b'\le a'/5 ,
\]
where primes denote the values at return. The passage avoids a
fixed neighborhood of $P$. If $a'<a_0$, all five frequencies at
return have a uniform positive lower bound.
\end{lemma}

\begin{proof}
Near $e_i$ the logarithmic rates of all other coordinates have
fixed signs and are bounded away from zero. Stop when the first
growing coordinate reaches a small fixed threshold. Forward
comparison for decaying coordinates and backward comparison for
growing ones give $\int(1-p_i)\dd\sigma=O(1)$ independently of
the duration $t$. Hence
\[
 \Delta L_j=-(A^0)_{ji}t+O(1+\epsilon_A t).
\]
Between fixed thresholds on a directed edge, the limiting orbit
takes bounded time. Continuous dependence supplies the same bound
for nearby passages. We divide losses and durations by $a$ and
omit additive errors $O(a^{-1}+\epsilon_A)$ until the final
estimates. Write $\beta=b/a$ and $\chi=c/a$. There is no upper
bound on $\chi$.

\lead{Arrival at the fourth vertex}
Along the edge from $e_3$ to $e_1$ both $g_4$ and $g_5$ are
strictly negative, and $(\log(p_1/p_3))'\ge.4$ near the edge.
These bounds and the smallness of $p_2$ give bounded time to
a neighborhood of $e_1$. There only $p_2$ grows, at limiting
rate one. The scaled visit lasts one unit and the scaled losses
of $3,4,5$ on arrival at $e_2$ are
$.5,\beta+.01,\chi+.15$. In particular, species four reaches
its threshold at $e_2$ before species three, since its scaled
time is
\[
 T=(\beta+.01)/1.13\le21/113<.186<.5 .
\]
On arrival at $e_4$ the losses of $1,3,5$ are
$.5T,.5-T,\chi+.15+.1T$. Species three and five now grow at
limiting rates $.185$ and $.1$. Define
\[
 H=\frac{.5-T}{.185},\qquad J=1.5+T+10\chi,\qquad r=\min(H,J).
\]
The scaled duration is $r$ to the stated accuracy. Indeed the
time to the threshold for species three already bounds the
duration by $O(a)$, so the error in the loss of species five,
divided by $a$, stays $O(a^{-1}+\epsilon_A)$ even for unbounded
$\chi$. At the first hit one loss is $O(1)$ and the other is
nonnegative, which yields the minimum formula also for near ties.

The scaled losses of $1,2,3$ on exit are
$X=.5T+.005r$, $.565r$ and $.5-T-.185r$. Put
\[
 S=\frac{.5-T-.185r}{.9},\qquad D_* = X+.3S,\qquad
 F=.565r-S+.5D_*,\qquad G=.3S+.5D_* .
\]
Here $S$ is the time species three would need at $e_5$, and
$D_*$ the subsequent time needed by species one at $e_3$.
For $0\le\beta\le1/5$ we have $1.5+T\le H$, so
$1.5+T\le r\le H$. On this trapezoid in $(\beta,r)$ all the
displayed expressions are affine. The four corners give
\[
 \begin{array}{c|cc}
 &\multicolumn{2}{c}{(F,G)}\\
 \beta & r=1.5+T & r=H\\ \hline
 0 &(16736/25425,2531/22600)&(341/226,1/113)\\
 1/5 &(25451/25425,1171/22600)&(8447/8362,212/4181)
 \end{array}
\]
and the following bounds throughout the trapezoid,
\begin{align*}
 0\le S<.236,\qquad .565r-S>.61,\qquad &.017<D_*<.103,\\
 F>.65,\qquad G>.008,\qquad &F/5-G>.019 .
\end{align*}

\lead{Competing exits}
To justify these times uniformly, observe that on columns $3,4,5$
of $A^0$ the row differences $3-4$ and $3-5$ are
$(.5,.185,1.2)$ and $(.1,.085,.9)$. Thus $p_3/p_4$ and $p_3/p_5$
grow at uniformly positive logarithmic rates near the $345$ face.
Both $p_1$ and $p_2$ are exponentially small at exit from $e_4$.

If $p_3$ is at least a fixed small $\nu>0$ at exit, the ratio
bounds give a bounded passage to a neighborhood of $e_3$. Indeed,
they suppress $p_4,p_5$ relative to $p_3$ in bounded time,
during which $p_1,p_2$ remain small. In this case $S$ is zero
to the stated accuracy and $p_4$ is still bounded below at the
end of the bounded passage.

Otherwise $p_5$ has reached its threshold. Choose $\nu$ below the
threshold for $p_3$ and small enough that continuation along
$4\to5$ gives a bounded flight into the neighborhood of $e_5$.
There $p_2,p_3$ grow at limiting rates $1,.9$. The margin
$.565r-S>.61$ forces $p_3$ to reach its threshold first, after
scaled time $S$. The losses of $1,4$ each increase by $.3S$.
The ratio bounds again give a bounded flight to $e_3$.
This argument includes periods near $e_5$ of length $o(a)$.

\lead{Return and exit from the cone}
At $e_3$ only species one grows, at limiting rate one, so the
section $p_1=\delta$ is reached after scaled time $D_*$. Species
two and four each lose $.5D_*$ and species five loses $.1D_*$.
In particular $p_4,p_5\le\delta$ at return, and
\[
 a'/a=F+O(a^{-1}+\epsilon_A),\qquad
 b'/a=G+O(a^{-1}+\epsilon_A).
\]
The strict margins give the desired inequalities. Species two is small along $3\to1$, and species three is small
along $1\to2\to4$. During the visit to $e_4$, species one is
small. From the exit at $e_4$ to the return, species two stays
small by the lower bound for $.565r-S$.
Thus the entire passage misses a fixed neighborhood of $P$.

If species three reaches its threshold first at $e_4$, then
$r=H$ up to the stated error, and $F(\beta,H)\ge8447/8362>1.01$.
Increasing $a_0$ and decreasing the parameter neighborhood makes
$a'>a$ in this case. Hence $a'<a_0$ requires that species five
attained its threshold at $e_4$. It then has bounded loss on
arrival at $e_3$, either by the direct bounded flight or because
it was the resident at $e_5$. Thus $c'/a=.1D_*+O(a^{-1}+\epsilon_A)$.
Since $a<a_0/.64$, all three losses at return are bounded.
Together with $p_1=\delta$ and $p_3$ close to one, this gives
the uniform interior bound.
\end{proof}

\subsection{Entry into the cone and permanence}

\begin{lemma}\label{lem:entry}
For all sufficiently close matrices with $\Delta_0(B)\ne0$, the
branch of $P$ entering $y>0$ in $z=0$ reaches $p_1=\delta$ near
$e_3$ with $a>a_0$, $b<a/5$ and $p_4<\delta$. For each such
fixed matrix every positive point sufficiently close to the
branch on the outgoing section $y=\rho$ also enters the cone of
Lemma~\ref{lem:cone}.
\end{lemma}

\begin{proof}
On $z=0$ the coordinate $\xi=p_1-\Phi_A(p_2,p_3)$ satisfies
\[
 \xi'=(\lambda_A+O(|\xi|+D))\xi,\qquad
 \lambda_A\longrightarrow 1/300 .
\]
Indeed $\xi=0$ is invariant and the $14$ edge is the unstable
direction at $Q$. At $D=\delta_Q$ the branch has
$\xi=\Delta_0(B)\to0$, while $p_2,p_3$ are bounded below.
For a nonzero displacement it reaches a fixed small level
$|\xi|=\xi_0$ after a time tending to infinity as $B\to B^0$.
The integral of $D+|\xi|$ is bounded by comparison from the
entrance for $D$ and from the exit for $|\xi|$. Since both
rates at $Q$ tend to $-.04$, the exit losses satisfy
\[
 L_2=\ell\to\infty,\qquad L_3=(1+o(1))\ell .
\]
Depending on the sign of $\xi$, the exit approaches one of two
points on the $14$ edge. One flows to $e_1$, the other to $e_4$.

The estimates of Lemma~\ref{lem:cone} apply to the nonzero
coordinates, now with times and losses divided by $\ell$ and
errors $o(1)$. On the route through $e_1$ the first visit lasts
one scaled unit. Thus the losses of $3,4$ at $e_2$ are $1.5,.01$.
The successive durations at $e_2,e_4,e_3$ are
\[
 T_0=1/113,\qquad H_0=(1.5-T_0)/.185,\qquad
 D_0=.5T_0+.005H_0 .
\]
This gives $(a,b)/\ell=(.565H_0+.5D_0,.5D_0)+o(1)$.
On the route directly to $e_4$ the two visits at $e_4,e_3$ have
durations $H_0=1/.185$, $D_0=.005H_0$. Species two retains its
initial loss, giving $(a,b)/\ell=(1+.565H_0+.5D_0,.5D_0)+o(1)$.
The limiting pairs $(a/\ell,b/a)$ are respectively
\[
 (19134/4181,187/38268),\qquad (301/74,1/301).
\]
In both cases $a/\ell>4$ and $0<b/a<.01$ for close matrices,
with $b\to\infty$. This proves strict entry on $z=0$.
For each fixed matrix off the hypersurface the passage is finite and the final
crossing transverse. Continuous dependence gives strict entry
also for nearby positive points, with no uniformity required as
the displacement tends to zero.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{dichotomy}]
Fix a sufficiently close $B$ off the hypersurface. Choose $U$
about $P$ disjoint from the passages of Lemma~\ref{lem:cone}.
After shrinking $U$, every positive orbit entering it reaches
the cone. Indeed, for any sequence of positive initial points
tending to $P$, \eqref{ppert} forces an exit at $y=\rho$ with
$z,\eta\to0$. The growth bound on $y$ ensures a finite hit,
and decay of $z$ and the contraction estimate for $\eta$ preclude
any earlier exit. The hit points converge to the point on the
unstable branch, so Lemma~\ref{lem:entry} applies.

Once in the cone, the orbit either returns with $a'<a_0$, reaching
a compact subset of the interior, or continues through infinitely
many passages outside $U$. Their times diverge, since each visit
to $e_1$ lasts at least $a/2$ for $a_0$ large. The average growth
estimate outside $U$ then forces a visit to $\min_i p_i>\epsilon$.
The same estimate applies to an orbit that never enters $U$.
We have found a $d>0$, depending only on the fixed matrix, such
that every positive orbit reaches $\min_i p_i\ge d$. Applying
this assertion to time translates gives arbitrarily late hits.

To pass from hits to a lower bound at all late times, let
$K=\{\min_i p_i\ge d/2\}$. Every point of $K$ reaches the open
set $\{\min_i p_i>d/2\}$ at some time at least one. The same
time works on a neighborhood of that point. A finite subcover
gives an upper bound $T_*$ on the chosen times. The image of
$K\times[0,T_*]$ under the flow is compact in the interior, so
iteration gives a uniform positive lower bound after first
entry into $K$. The mass bounds transfer it to the populations.
\end{proof}

The entry time from the outgoing branch to the cone diverges
as the displacement tends to zero. The proof gives permanence
for each fixed matrix off the hypersurface, allowing very long
excursions near $Q$.

\section{An open set of nonpermanent competition systems}\label{openrob}

At the first matrix, growth of species five competes with the
instability along the $14$ edge. We can remove the latter by
replacing $Q$ with the vertex $e_4$. In the
next matrix all three base species decline at $e_4$ and species
five is its only invader. The return then persists even when the
intrinsic growth rates change independently.

\subsection{A return through two vertices}\label{osimple}

\begin{theorem}\label{openfamily}
Let $b_*=\one$ and $B_*=3\one\one^{\mathsf T}-A$, where
\begin{equation}\label{openmat}
 A=\frac1{100}\begin{pmatrix}
 0&-50&100&-100&-10\\
 100&0&-50&-100&100\\
 -50&100&0&-100&50\\
 20&20&20&0&-200\\
 -1&-1&-1&100&0
 \end{pmatrix}.
\end{equation}
All coefficient pairs in some neighborhood of $(b_*,B_*)$ give
strictly competitive systems satisfying \eqref{CW}. Their solutions
satisfy \eqref{oscillate} on a common nonempty open set of positive
initial conditions.
\end{theorem}

\begin{proof}
\lead{Boundary equilibria and weights}
Applying the determinant test of \sect{ex} to $B_*$ gives
nonzero determinants for all 31 nonempty principal submatrices.
For each rejected support $I$ the table records one negative
coordinate of $(B_*)_{II}^{-1}\one_I$.
\begin{center}
\small
\begin{tabular}{@{}cl@{}}
\toprule
Coordinate & Rejected supports\\
\midrule
1 & $12,134,1245$\\
2 & $23,124,235,2345$\\
3 & $13,234,1345$\\
4 & $14,24,34,1234,145$\\
5 & $25,35,45,125,1235$\\
\bottomrule
\end{tabular}
\end{center}
Every remaining solution is strictly positive on its support.
As before write $p=X/N$, $N=\sum X_i$, $M=p^{\mathsf T}Ap$ and
$g=Ap-M\one$, now using the fixed matrix \eqref{openmat}.
At a nonzero equilibrium for the central parameters the rate
vector is $g/(3-M)$. The columns of $A$ give $g$ at the five
vertices. The remaining nonzero boundary equilibria give
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$I$ & $g_1$ & $g_2$ & $g_3$ & $g_4$ & $g_5$\\
\midrule
$123$ & 0&0&0&$1/30$&$-53/300$\\
$15$ & 0&$111/110$&$-2/5$&$1/110$&0\\
$135$ &0&$179/190$&0&$-159/190$&0\\
$245$ &$-2951/5640$&0&$959/1128$&0&0\\
$345$ &$4254/5035$&$-409/1007$&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
Rule~\eqref{edge} gives 29 edges. The four SCCs, in topological
order, are the origin, $\{15,245,345,135\}$, $\{123\}$ and the
five singleton labels. The second component contains a cycle in
the displayed order, the only successor of $123$ is $4$, and no
edge leaves the singleton labels. Use $(2,2,2,1,7)$ on those
labels, $(1,1,1,6,1)$ on $123$ and $\one$ elsewhere. The least
weighted population rate is $7/850$, attained at $123$.
The strict tests persist for all nearby coefficient pairs.
The barycenter identity of \sect{bary} extends these equilibrium
tests to every boundary ergodic probability.

\lead{The frequency equations under perturbation}
Put $\eta=\|b-b_*\|+\|B-B_*\|$. Since the entries of $B_*$ lie
in $[2,5]$, logistic comparison gives a compact global attractor
and makes $1/10\le N\le1$ forward invariant for $\eta$ small.
In time $\dd\sigma=N\dd t$,
\begin{equation}\label{openerror}
 (\log p_i)'=\frac{b_i-p^{\mathsf T}b}{N}-(Bp)_i+p^{\mathsf T}Bp
             =g_i(p)+O(\eta)
\end{equation}
uniformly on this mass interval. The proof will use only the
uniform bound on the error, even if it varies in time. In
particular the frequencies may depend on the total mass.

As in \sect{RPS}, let $y=p_4$, $z=p_5$, $s=p_1+p_2+p_3$,
$q_i=p_i/s$ for $i\le3$ and $R=27q_1q_2q_3$. Fix $\delta>0$
small and start near $e_4$ on
\begin{equation}\label{opensect}
 s=\delta,\qquad q_i\ge1/4\ (i\le3),\qquad
 z=e^{-H},\qquad 1/10\le N\le1 .
\end{equation}
We estimate one return along arbitrary sequences of these points
with $H\to\infty$ and $\eta\to0$. All durations refer to
$\sigma$. On bounded intervals \eqref{openerror} gives convergence
to the central frequency flow for convergent initial frequencies,
by the Lipschitz bound on that field and Gronwall's inequality.

\lead{The two vertices}
At $e_4$ the three base rates are $-1$ and the fifth rate is $1$.
Up to the hit of a fixed small $z=\alpha$, $s$ decays and $z$
grows at absolute logarithmic speeds exceeding $.8$. Hence
the duration is $O(H)$ and $\int(s+z)\dd\sigma=O(1)$ by comparison
from the two endpoints. Replacing rates by their values at $e_4$
costs $O(1+\eta H)=o(H)$ in the logarithms. The visit lasts
$H+o(H)$ and $\log p_i=-H+o(H)$ for $i\le3$. On the limiting
edge $g_5-g_4=y+2z>0$, so a bounded flight takes the orbit to
$z=1-\beta$ for fixed small $\beta>0$.

At $e_5$ the rates of $p_1,p_2,p_3,y$ are $-.1,1,.5,-2$.
Until $p_2$ or $p_3$ reaches $\beta$ we have $1-z\le3\beta$,
with bounded integral by the same exponential comparisons.
The first hit takes $O(H)$ time. A hit by $p_3$ first would take
$2H+o(H)$, forcing $p_2$ above its threshold. Thus $p_2$ arrives
first after $H+o(H)$. On the limiting edge to $e_2$,
$g_2-g_5=z+.01p_2>0$. A bounded flight reaches $z=\gamma$,
for small fixed $\gamma>0$, with
\[
 (\log p_1,\log p_2,\log p_3,\log y)=(-1.1,0,-.5,-2)H+o(H).
\]

\lead{Recovery in the triangle}
The first three entries of column four coincide, so their
contribution cancels from the relative frequencies. We obtain
\[
 (\log R)'=s(3\textstyle\sum_{i=1}^3 q_i^2-1)/4+O(z+\eta).
\]
Stop on reaching $R=1/2$ or $y=e^{-H}$. On $s=1$ we have
$g_5\le-.01$. Thus for $\gamma,\eta$ small and $H$ large,
$(\log z)'\le-.005$ and $(\log R)'$ has a positive lower bound
until the stop. The duration is $O(H)$ and
$\int(y+z)\dd\sigma=O(1)$.

As in \sect{RPS}, $\int M\dd\sigma=o(H)$ uniformly on all
initial subintervals. Here the frequencies need not solve an
autonomous equation. To check invariance of any limiting empirical
measure over lengths $t$ comparable to $H$, take a smooth test
function $\varphi$ and write $F_i(p)=p_ig_i(p)$. By
\eqref{openerror},
\[
 \frac1t\int_0^t \nabla\varphi(p)\cdot F(p)\dd\sigma
 =\frac{\varphi(p(t))-\varphi(p(0))}{t}+O_\varphi(\eta).
\]
This tends to zero. Applying the resulting identity also to
$\varphi$ composed with the central flow gives invariance.
The measure is supported on $s=1$, $R\le1/2$, where recurrence
and \eqref{div} force it onto the three vertices. There $M=0$.
Shorter intervals of length $o(H)$ already give the desired bound.

On each initial subinterval put $u_i=\int p_i\dd\sigma$ for
$i\le3$ and $A_0=A_{123,123}$. Integrating the first three
logarithms and using $\log p_i\le0$ gives
\[
 A_0u\le(1.1,0,.5)^{\mathsf T}H+o(H),\qquad
 u\le(27,31,54)^{\mathsf T}H/35+o(H),
\]
since $A_0^{-1}$ has positive entries. Thus
\[
 \log y\le-2H+.2\sum_i u_i+o(H)\le-1.36H+o(H).
\]
This excludes the early hit by $y$. At $R=1/2$ all base
frequencies are bounded below, so the leading inequalities for
$u$ become equalities. Substituting $\sum_i u_i=(16/5)H+o(H)$
in the last two logarithmic equations gives
\[
 \log y=-\tfrac{34}{25}H+o(H),\qquad
 \log z=-\tfrac{4}{125}H+o(H).
\]

\lead{Growth of the fourth species}
Continue to a fixed small $y=\rho$. On $z=0$,
\[
 g_4=s\left[\left(.2-\tfrac12\sum_{1\le i<j\le3} q_iq_j\right)s+y\right].
\]
Since $\sum_{i<j}q_iq_j\le1/3$, the growth rate of $y$ stays
uniformly positive and that of $z$ uniformly negative until this
hit, by continuity near $s=1$. The duration is comparable to $H$,
and $\int(y+z)\dd\sigma=O(1)$. For any fixed small $\kappa>0$
the derivative of $\log R$ is bounded below by a positive constant
on $1/2\le R\le1-\kappa$ once $H$ is large and $\eta$ small.
Thus the orbit enters $R>1-\kappa$ in bounded time and stays
there until the hit. In the joint limit $q$ tends to the center
at exit, and the mean rates of $y,z$ tend to their values
$1/30,-53/300$ there. The duration is $(204/5)H+o(H)$.

On the limiting orbit $z=0$, $q_i=1/3$, these proportions are
constant and $y$ increases to one. The flight back to $s=\delta$
is therefore bounded and the crossing transverse. At return
$q_i\to1/3$ and
\[
 H_{\rm new}=-\log z_{\rm new}
 =\left(\frac4{125}+\frac{53}{300}\frac{204}5\right)H+o(H)
 =\frac{181}{25}H+o(H).
\]

\lead{Uniform iteration}
There exist $\eta_0>0$ and $H_0$ such that whenever $\eta<\eta_0$
and $H\ge H_0$, the orbit returns to \eqref{opensect} with
$H_{\rm new}\ge7H$. Indeed a failure for arbitrarily small
$\eta$ and arbitrarily large $H$ would contradict the joint
limit. Shrinking $\eta_0$ and increasing $H_0$ also give
$\min_i p_i\le e^{-.01H}$ throughout the return. During the
first half of the visit to $e_4$ use backward comparison for $z$,
and during the second half forward comparison for $s$, since
the visit lasts at least $.9H$. Use $p_1$ from the first exit
through the visit to $e_5$, then $y$ during cyclic recovery,
and $z$ from $R=1/2$ to the return. The respective starting
logarithms have leading coefficients $-1,-2,-.032$, the bound
on $y$ holds at every intermediate time, and bounded flights
change logarithms by $O(1)$.

The durations diverge on iteration. All three base frequencies
and $y$ recover on the section, and $z$ reaches $\alpha$ on each
visit to $e_4$. Conversely the base frequencies become small on
leaving $e_4$, $y$ on leaving $e_5$, and $z$ at return. The mass
bounds transfer all assertions to the populations. Finally $s'<0$
on the initial section. For the central parameters choose a point
a short time before a crossing with all section inequalities strict
and $H>H_0$. By transversality a neighborhood of that point crosses
the same strict section for all sufficiently close parameters.
This gives the common open set.
\end{proof}

\subsection{Independent perturbations in higher dimensions}

\begin{corollary}\label{olift}
For every $n\ge5$ there is a nonempty open set of strictly
competitive coefficient pairs $(b,B)$ satisfying \eqref{CW}
for which $\min_i X_i(t)\to0$ on a common nonempty open set of
positive initial conditions. The center can be chosen rational
with $b_i=1$ and $B_{ii}=2$ for every $i$.
\end{corollary}

\begin{proof}
For $k=n-4\ge2$, replace species five in Theorem~\ref{openfamily}
by $k$ species with total $Y=\sum_{a=1}^k Y_a$. As in
Proposition~\ref{split}, use $Y$ in the first four equations
and give copy $a$ the old fifth rate at $Y$ minus
$\lambda(Y_a-Y/k)$ for small rational $\lambda>0$. All competition
coefficients stay positive. At equilibrium with $q\ge1$ copies
present, each resident copy has size $Y/q$. Hence the projected
system increases the fifth diagonal entry by $\lambda(1/q-1/k)$
and each missing copy has rate $\lambda Y/q>0$. For $q=0$
all copy rates equal the old fifth rate.

The strict determinant, feasibility, missing-sign and weight
tests for the old system persist under these small diagonal
changes. To see that every new principal submatrix with $q>0$
is nonsingular, let $J$ be the resident indices among the first
four species and let $B_\xi$ be the projected principal matrix
on $J\cup\{5\}$, with $\xi=\lambda(1/q-1/k)$ added to its last
diagonal entry. For the enlarged principal matrix $\widehat B$
write $\Pi(x,v)=(x,\sum_{a=1}^q v_a)$. Summing the $q$ copy rows
gives
\[
 \Pi\widehat B=\operatorname{diag}(I_{|J|},q)B_\xi\Pi .
\]
The factor $q$ multiplies the last row and also the last entry
on the right of the equilibrium equations. Since $\widehat B$
acts as $\lambda I$ on $\ker\Pi$, passage to the quotient gives
\begin{equation}\label{copydet}
 \det\widehat B=q\lambda^{q-1}\det B_\xi\ne0 .
\end{equation}

As in the proof of Proposition~\ref{split}, each edge projects to equality or
to an old edge, allowing the full old label. A segment through
that label reduces to a direct edge by \eqref{shortcut}. The
proper projections of any one SCC therefore lie in one old SCC.
Divide its fifth weight equally among the copies. This preserves
the weighted test when $q=0$, and any missing copies add positive
terms when $q>0$. A boundary label projecting to the full set
lacks a copy and admits every positive weight. Thus after fixing
$\lambda$ sufficiently small, all tests persist under independent
small changes of the enlarged coefficients.

For the dynamics, the copies may now have unequal sizes. Write
$u_a=Y_a/Y$, $N=\sum_{i=1}^4X_i+Y$ and $z=Y/N$. For coefficient
perturbations of size $\eta$ the same mass interval is forward
invariant. The difference between the per capita rate of $Y$ and
the old fifth rate is
\[
 -\lambda Y\left(\sum_a u_a^2-1/k\right)+O(\eta),
\]
by averaging with weights $u_a$. Thus the five aggregate frequencies
satisfy \eqref{openerror} with error $O(\lambda+\eta)$ uniformly
in the proportions. The return estimates used only this bound.
Choose $\lambda$ small enough for those estimates and the graph
tests, then $\eta$ small enough for both to persist. A strict
transverse crossing, with any fixed positive initial proportions
on the section, gives a common open set as before. The minimum
individual population is at most the smallest aggregate population.

For $n=5$ Theorem~\ref{openfamily} applies directly. Finally,
for each $n$ fix the central matrix $\widetilde B$ and rescale
$X_i$ to $\widetilde B_{ii}X_i/2$. This conjugacy maps coefficient
neighborhoods to neighborhoods, preserves the conclusions and
makes every central diagonal entry equal to two.
\end{proof}

This proves Theorem~\ref{rmain} together with
Theorem~\ref{dichotomy}. The neighborhood in Corollary~\ref{olift}
may depend on $n$.

\section{Time averages over successive returns}\label{consequences}

The three growth vectors in the introduction have a positive mean.
A trajectory weights each vector by the time it spends near the
corresponding vertex. To compute these weights for the original
populations, we must convert the occupation times in \sect{tube}
from $\sigma$ back to $t$.

For the matrix \eqref{mat} put
\[
 \mathcal V=\{Q,Z,e_1,e_2,e_3,P\},\qquad
 (c_Q,c_Z,c_{e_1},c_{e_2},c_{e_3},c_P)
       =(1,.04,.008,.008,.016,.276).
\]
For $V\in\mathcal V$ set $d_V=2-V^{\mathsf T}AV$ and $X^V=V/d_V$.
The point $X^V$ is the population equilibrium with frequency $V$.

\needspace{12\baselineskip}
\begin{corollary}\label{occupation}
Let $t_k$ be the successive return times in the original time
variable chosen by iterating Proposition~\ref{return}. Then
\begin{equation}\label{physicalaverage}
 \frac{1}{t_k}\int_0^{t_k}\delta_{X(t)}\dd t
 \ \rightharpoonup\
 \nu=\frac{1}{L}\sum_{V\in\mathcal V} c_Vd_V\,\delta_{X^V},
 \qquad L=\sum_{V\in\mathcal V}c_Vd_V=\frac{199}{75}.
\end{equation}
The empirical probabilities do not converge as continuous time
tends to infinity.
In fact
\[
 \lim_{k\to\infty}\frac{\log X_5(t_k)}{t_k}
    =-\frac{.0618}{L},\qquad
 \limsup_{t\to\infty}\frac{\log X_5(t)}{t}=0.
\]
\end{corollary}

\begin{proof}
Consider one circuit starting with parameter $H$. Divide its
occupation measure in $\sigma$ time by $H$. Its projection onto
the frequency simplex converges to $\sum_V c_V\delta_V$.
For the visits to $Q,Z,P$ this follows from the bounded integrals
of the distances to these points and the durations in \sect{tube}.
For the cyclic passage the empirical measure argument of
\sect{RPS} confines every limit to the three vertices. The
integrals of $p_i/H$ then determine the three masses separately.
Flights of bounded length disappear in this limit.

The mass $N$ stays in a compact subinterval of $(0,\infty)$ after
a finite time. Thus joint occupation measures of $(p,N)$ have
subsequential limits, invariant in $\sigma$ time by translation
of the integration interval. Over each of the six fixed
frequencies $V$, the equation $N'=1-d_VN$ has only one recurrent
point, $1/d_V$. This determines the joint limit uniquely.
Since $\dd t=\dd\sigma/N$, changing back to population time
multiplies each mass by $d_V$. The duration of the circuit in
that time is $LH+o(H)$, where $d_Q=2+1/300$, $d_P=2-1/6$ and
the other four factors are $2$.

The normalized averages on the individual circuits therefore
converge to $\nu$. Their duration-weighted averages have the same
limit, giving \eqref{physicalaverage}. At $X^V$ the growth vector
is $g(V)/d_V$. Hence
\[
 r(\nu)=\frac1L\sum_V c_Vg(V)=-\frac{.0618}{L}e_5
\]
by the return identity. Integration of the fifth logarithmic
equation gives the limit along $t_k$. At the exits $z=\alpha$
from the neighborhood of $Q$, however, $X_5=\alpha N$ is bounded
away from zero. These exits recur arbitrarily late, and the
population is bounded above. This proves the asserted limsup and
rules out convergence of the empirical probabilities, since
$f_5$ is continuous on the compact orbit closure.
\end{proof}

The measure in \eqref{physicalaverage} gives mass to two graph
components. Each admits a positive weight, yet the mean growth
vector of their mixture has negative scalar product with every
positive weight. The entire leading term in the logarithmic loss
comes from species~5. On every circuit, however, the fifth
population again exceeds a fixed positive level.

This computation distinguishes two uses of invariant measures.
The measure in \eqref{physicalaverage} is attained along a positive
orbit. The common data of Theorem~\ref{paired} contain a measure
with all five mean rates negative, given in \eqref{mixture}.
Neither system can realize that measure even along a subsequence
of empirical averages of a positive orbit. Indeed, integrating
the logarithmic equations would force each of the first three
populations to tend to zero along the subsequence, whereas their
sum tends to one.

\lead{Fluctuations in the rate of extinction}
For the polynomial pair we can go further and compute the full
range of limiting logarithmic growth rates along the open set
of \sect{plusdecay}. The projected coordinates $A,B,L_1,C$ below
are the four corners of Figure~\ref{squarefigure}.

\begin{proposition}\label{twoexp}
For every orbit of $\mathcal S_+$ starting in \eqref{region},
the limit points of $t^{-1}\log X_5(t)$
form the interval $[-2,-3/2]$. In particular,
\begin{equation}\label{exactext}
 \liminf_{t\to\infty}\frac{\log X_5(t)}t=-2,\qquad
 \limsup_{t\to\infty}\frac{\log X_5(t)}t=-\frac32 .
\end{equation}
At successive crossings of $U=0$ with $V<0$ and with $V>0$,
respectively, the empirical probabilities of $(R,y)$ converge to
\[
 \frac{5\delta_A+5\delta_B+7\delta_{L_1}+7\delta_C}{24},
 \qquad
 \frac{\delta_A+\delta_B+\delta_{L_1}+\delta_C}{4}.
\]
\end{proposition}

\begin{proof}
Let $t_k$ be the crossings with $V=-h_k<0$. The relation
$h_{k+1}-h_k=2h_k/5+O(1)$ in \eqref{cornertimes} gives
\[
 \sum_{j<k}h_j=\tfrac52 h_k+O(k),\qquad k=o(h_k),
\]
since the $h_k$ eventually grow at least geometrically.
Over one circuit the integrals of a Lipschitz function of $(R,y)$
differ by $O(1)$ from the sum of its corner values multiplied by
the four durations in \eqref{cornertimes}. Indeed the distance to
the corner off the two strips is $O(e^{-|U|}+e^{-|V|})$ and the
strip crossings have bounded length. Summing and dividing by
$h_k$ gives the four limiting times $(5,5,7,7)/2$ up to $t_k$.
At the next crossing with $V>0$, the first two times have each
increased by one in these units. Normalization and uniform
approximation of continuous tests by Lipschitz functions prove
both weak limits. They concern the projection only and do not
specify the distribution along either triangle.

In particular $t_k/h_k\to12$ and $(\log z(t_k))/h_k\to-18$,
using the last rate column of \eqref{cornertimes}. For
$\tau=(t-t_k)/h_k$, the partial visit estimates there give
uniformly over a circuit
\[
 \frac{\log z(t)}{t}=
 \begin{cases}
 (-18-5\tau)/(12+\tau)+o(1),&0\le\tau\le2,\\
 (-30+\tau)/(12+\tau)+o(1),&2\le\tau\le24/5 .
 \end{cases}
\]
The $O(1/h_k)$ shifts of the endpoints are absorbed in the error
by boundedness of $f_5$. The first expression decreases from
$-3/2$ to $-2$, and the second increases back to $-3/2$.
Continuity gives every intermediate limit.
\end{proof}

Thus the mean logarithmic growth rate keeps fluctuating even
as the fifth population tends to zero. In
Corollary~\ref{occupation} the same species returns to a fixed
positive level. In both cases the time spent near each community
determines the observed growth rates.

\appendix

\section{Delayed recovery in a six-species system}\label{six}

The return in \sect{tube} depends on how closely the frequencies
follow a connection to a saddle. In the following affine example,
the quantity that determines the return is the time integral of
the total density of three species. Two of them recover more slowly
than the third. Their delay lowers this integral and postpones the
recovery of the fourth population.

Write $X=(x_1,x_2,x_3,y,z,w)$, $s=x_1+x_2+x_3$ and
$d=(0,.4,.4)$. For cyclic orderings $(i,j,k)$ of $(1,2,3)$ take
the rates
\begin{equation}\label{lv}
 \begin{aligned}
 f_i &=1-s+x_j-\tfrac12x_k-2z-d_i w,\qquad i=1,2,3,\\
 f_4 &=s-1.1-y,\\
 f_5 &=1-z-2s+10000y-2w,\\
 f_6 &=1-w-2s+31z .
 \end{aligned}
\end{equation}
Here $z$ acts equally on the first three species, whereas $w$
spares $x_1$ and suppresses $x_2,x_3$. At high total density,
$y$ can grow and in turn bring $z$ back. We measure a return by
the smallness of $w$ when $z$ crosses $.01$ upwards.

\begin{proposition}\label{tlv}
System \eqref{lv} satisfies \eqref{CW}. On the section
\begin{equation}\label{sect}
 z=.01,\qquad w=e^{-32T},\qquad
 x_i\ge.2\ (i\le3),\qquad s\le1.2,\qquad .08\le y\le.1 ,
\end{equation}
every sufficiently large $T$ gives a later return with
\[
 T_{\rm next}=\frac{173207}{159776}\,T+O(1).
\]
The error is uniform over the section. In particular there is a
positive solution with $\liminf_{t\to\infty}X_6(t)=0$.
\end{proposition}

\subsection{Three identities and the boundary communities}

For $s>0$ put $p_i=x_i/s$, $e_2=\sum_{i<j\le3}p_i p_j$,
$Q=\sum_{i=1}^3p_i^2$, $\bar d=\sum_{i=1}^3d_i p_i$ and
$R=27p_1p_2p_3$. Weighted and unweighted summation of the three
base rates gives
\begin{align}
 \dot s/s &=1-s+\tfrac12se_2-2z-\bar d w,\label{stot}\\
 \frac{\mathrm d}{\mathrm dt}\log(x_1x_2x_3)
     &=3-2.5s-6z-.8w,\label{logs}\\
 \frac{\mathrm d}{\mathrm dt}\log R
     &=\tfrac14s(3Q-1)+(3\bar d-.8)w.\label{norm}
\end{align}
The last two equations require positive $x_i$. The cancellation of
$z$ in \eqref{norm} allows us to track the relative densities.
The product in \eqref{logs} then recovers the integrated density
without having to determine the order of the visits to the axes.

Since $e_2\le1/3$, we have $\dot s\le s(1-5s/6)$. Successive
scalar comparisons for $s,y,z,w$ give global existence and a
compact absorbing box, hence a compact global attractor. For
orbits from \eqref{sect}, the same comparisons give
\[
 s\le1.2,\qquad y\le.1,\qquad z\le1001,\qquad w\le1+31\cdot1001.
\]

\lead{Equilibrium supports}
By \eqref{baryrate} it suffices to enumerate boundary equilibria.
Suppose first that $w>0$. If $z=0$, then $w=1-2s$ forces $s<.5$.
For $s>0$, \eqref{stot} would give $\dot s/s\ge1-s-.4w>0$,
so only label $6$ occurs. If $z>0$ and $y=0$, the two equations
$2w=1-z-2s$ and $w=1-2s+31z$ would give $w=-32z$.
Finally $y,z>0$ requires $s>1.1$. With only one or two base
residents, at least one has $x_j=0$ in its equation and
hence has negative growth. All three base residents would give full support.

Now let $w=0$. On a cyclic edge with $x_i,x_j>0$ and $x_k=0$
the difference of the two per capita rates is $x_j+x_i/2>0$.
If all three are present, equality of the cyclic expressions
$x_j-x_k/2$ forces $x_1=x_2=x_3$. With one or three base residents,
respectively, the remaining equilibrium equations are
\[
 \begin{aligned}
 s&=\kappa(1-2z),\qquad \kappa=1\ \text{or}\ 6/5,\\
 y&=0\ \text{or}\ y=s-1.1,\qquad
 z=0\ \text{or}\ z=1-2s+10000y .
 \end{aligned}
\]
Solving with the indicated positivity constraints and including
$s=0$ gives the table below. In the rows $i,i5$ the first three
columns follow the cyclic order $(i,j,k)$. Elsewhere they follow
the order $(1,2,3)$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.21}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Residents & $r_i$ & $r_j$ & $r_k$ & $r_4$ & $r_5$ & $r_6$\\
\midrule
$O$&1&1&1&$-1.1$&1&1\\
$i$&0&$-1/2$&1&$-.1$&$-1$&$-1$\\
$i5$&0&$-1/6$&$1/3$&$-23/30$&0&$32/3$\\
$123$&0&0&0&$.1$&$-1.4$&$-1.4$\\
$1234$&0&0&0&0&$998.6$&$-1.4$\\
$1235$&0&0&0&$-149/190$&0&$224/19$\\
$12345$&0&0&0&0&0&$10776/119981$\\
$5$&$-1$&$-1$&$-1$&$-1.1$&0&32\\
$6$&1&$.6$&$.6$&$-1.1$&$-1$&0\\
\bottomrule
\end{tabular}
\end{center}

\lead{Components and weights}
The graph has thirteen vertices and 38 edges. Write
$I=\{1,2,3\}$ for the three singleton labels,
$J=\{15,25,35\}$, and $K=\{123,1234,1235,12345,5,6\}$.
The vertices of $I$ form a terminal directed triangle, the origin
has no incoming edge, and the only entries into the triangle $J$
from outside are from the origin. The cycle
$123\to1234\to5\to6\to123$ and the paths
$1234\to1235\to123$ and $1234\to12345\to5$ show that $K$ is
strongly connected. The resulting graph of components and the
weights are
\begin{center}
\begin{tikzpicture}[n/.style={rounded corners=2pt,draw=teal,fill=pale,minimum width=1.45cm,minimum height=.56cm},
 a/.style={-{Stealth[length=2.1mm]},draw=ink,line width=.65pt}]
 \node[n] (o) at (0,0) {$O$};
 \node[n] (i5) at (3,0) {$J$};
 \node[n] (c) at (6,0) {$K$};
 \node[n] (i) at (9,0) {$I$};
 \draw[a](o)--(i5); \draw[a](i5)--(c); \draw[a](c)--(i);
 \draw[a](o) to[bend left=13] (c); \draw[a](i5) to[bend right=13] (i);
 \draw[a](o) to[bend left=19] (i);
\end{tikzpicture}
\par\smallskip
\begin{tabular}{@{}llr@{}}
\toprule
Component & Weight & Minimum weighted rate\\
\midrule
$\{O\}$ & $(15.7,.1,.1,14.1,.002,1)$ & $1.392$\\
$J$ & $(1,1,1,1,1,1)$ & $151/15$\\
$K$ & $(15.7,.1,.1,14.1,.002,1)$ & $9/1250$\\
$I$ & $(1,1,1,1,.1,.1)$ & $1/5$\\
\bottomrule
\end{tabular}
\end{center}
The smallest margin occurs at $123$, where it equals
$14.1\cdot.1-1.4(1+.002)=9/1250$. This proves \eqref{CW}.

\subsection{Suppression of the base populations and recovery of the first}

Start at \eqref{sect}, which contains points with all $x_i=.4$.
The coefficient $32$ in the definition of $T$ is the growth rate
of $w$ at the equilibrium $z=1$ with all other species absent.
We first show that the time spent growing to $w=.01$ is $T+O(1)$.
All bounds below are uniform for large $T$ and all initial points
in \eqref{sect}. Integrals refer to the current passage.

\lead{Growth of $z$ and then of $w$}
Stop when $w=.01$. For large $T$, the bound on $z$ and hence on
$f_6$ guarantees at least one unit of time before this stop.
During that unit $y\ge.08e^{-1.2}>.02$ and $\dot z/z\ge198-z$.
Thus $z$ reaches $2$ by time $.05$ and stays above $2$ up to
time one. Equation \eqref{stot} gives
$s(1)\le1.2e^{-3(.95)}<.1$. The inequalities $s\le.1$ and
$z\ge.75$ then persist until the stop. Indeed at $s=.1$ the
right side of \eqref{stot} is negative, and at $z=.75$ we have
$f_5\ge1-.75-.2-.02>0$. In this region $s$ and $y$ decrease
exponentially, while $f_6\ge20$. The stop is finite and
$\int(s+y+w)\dd t=O(1)$, with the bound for $w$ obtained by
backward comparison from the stop.

Write $t_1$ for the duration. Both endpoint values of $z$ are
bounded above and away from zero, so integration of $f_5$ gives
$\int z\dd t=t_1+O(1)$. The $w$ equation now reads
$32T=32t_1+O(1)$. Inserting this into the other logarithmic
equations yields
\[
 t_1=T+O(1),\qquad \log x_i=-T+O(1)\ (i\le3),\qquad
 \log y=-1.1T+O(1).
\]

\lead{The delay of $x_2$ and $x_3$}
Stop next when one of the $x_i$ reaches $.01$. This takes more
than any fixed time for large $T$ since each $x_i$ starts
exponentially small and all rates are bounded. Until the stop,
$s\le.03$ and $y$ decreases. The inequality $f_6\ge.94-w$ gives
$w\ge.8$ after a bounded time. Thereafter $f_5\le-.5-z$ for large
$T$, so $\int z\dd t=O(1)$.

For $i=2,3$ and $w\ge.8$ the relative growth rate satisfies
\[
 \frac{\mathrm d}{\mathrm dt}\log(x_i/x_1)
 \le1.5s-.4w\le-.275.
\]
The initial ratios are bounded. Thus after a bounded time $x_1$
is the largest base population, and once $z\le.01$ its rate is
at least $1-.03-.015-.02=.935$. It reaches $.01$ first, in finite
time. Backward comparison for $x_1$ gives $\int s\dd t=O(1)$.
Also $\int y\dd t=O(1)$, and the two endpoint values of $w$
lie in a fixed compact subinterval of $(0,\infty)$. If $t_2$
is the duration, the $w$ equation gives
$\int w\dd t=t_2+O(1)$. Integrating $f_1$ first and then the
remaining rates gives
\begin{equation}\label{pass2}
 \begin{aligned}
 t_2&=T+O(1), &\log x_i&=-.4T+O(1)\quad(i=2,3),\\
 \log z&=-T+O(1), &\log y&=-2.2T+O(1).
 \end{aligned}
\end{equation}
Although $x_1$ has returned to a fixed level, the product of the
three base densities has logarithm $-.8T+O(1)$.

\subsection{The effect of the delay on the return time}

Reset the time origin at \eqref{pass2} and let $\tau$ be the
first time $y$ reaches $.05$. We will show that this time is
finite and
\begin{equation}\label{recover}
 R(\tau)=1-o(1),\qquad s(\tau)=1.2-o(1),\qquad
 \int_0^\tau (w+z+y)\dd t=O(1).
\end{equation}
The first two estimates ensure that the product $x_1x_2x_3$ has
recovered by time $\tau$. The integral estimate allows us to
compute the cost of this recovery from \eqref{logs}.

\lead{Recovery of the three relative densities}
For $0\le t\le15T$, the bound $f_4\le.1$ gives
$y\le\exp(-.7T+O(1))$. In bounded time the orbit enters the region
\[
 s\ge.85,\qquad w\le.001,\qquad z\le.001 .
\]
Indeed on every fixed interval any limiting orbit from
\eqref{pass2} has only $x_1,w$ present. There
$\dot x_1=x_1(1-x_1)$ and $\dot w=w(1-w-2x_1)$, with
$x_1(0)=.01$ and $w(0)$ in a fixed compact interval. Convergence
to $(1,0)$ is uniform on these initial data, so continuous
dependence gives the entrance. As long as $y\le10^{-5}$, the
region is forward invariant by \eqref{stot} and the last two
equations of \eqref{lv}. In particular $f_5\le-.6$ and
$f_6\le-.669$ there.

On the boundary of the frequency triangle $Q\ge1/2$. Thus some
fixed $\rho>0$ satisfies $Q\ge.48$ whenever $R\le\rho$. In this
range \eqref{norm} gives
\[
 \frac{\mathrm d}{\mathrm dt}\log R
 \ge .85(3\cdot.48-1)/4-.8\cdot.001>.09.
\]
At entrance $\log R=-.8T+O(1)$ by \eqref{pass2}. Hence $R\ge\rho$
by time $10T$ and thereafter until $y=10^{-5}$. For any fixed
$0<\eta<1-\rho$, the function $3Q-1$ has a positive minimum on
$\rho\le R\le1-\eta$. Since $w$ is exponentially small by time
$10T$, a further bounded time depending on $\eta$ suffices to
obtain and preserve $R\ge1-\eta$. Thus $R\to1$ and $e_2\to1/3$
uniformly from time $12T$ until $y=10^{-5}$. In \eqref{stot} this
puts the coefficient of $s$ in $\dot s/s$ within $o(1)$ of $-5/6$,
with constant term $1+o(1)$. Logistic comparison gives
$s=1.2-o(1)$ uniformly from time $15T$ until the same hit.

\lead{Recovery of $y$}
After time $15T$, $f_4\ge.08$ until $y=10^{-5}$, so this level
is reached in finite time. The state there tends to
$x_i=.4$ for $i\le3$, $z=w=0$, $y=10^{-5}$. The limiting solution
keeps the first three coordinates fixed and satisfies
$\dot y=y(.1-y)$. Its crossing of $.05$ is transverse. Continuous
dependence gives a bounded final passage to $.05$ and the two
endpoint estimates of \eqref{recover}. The integral of $y$ is
bounded by its exponential smallness up to time $15T$, backward
comparison from $10^{-5}$, and the bounded final passage. The
integrals of $w,z$ are bounded by exponential decay between
the two bounded end intervals. This proves \eqref{recover}.

\lead{The integrated density}
Put $S=\int_0^\tau s(t)\dd t$. Over this interval
$\log(x_1x_2x_3)$ increases by $.8T+O(1)$, while $\log y$
increases by $2.2T+O(1)$. Equations \eqref{logs} and \eqref{lv},
with \eqref{recover}, therefore give
\[
 3\tau-2.5S=.8T+O(1),\qquad S-1.1\tau=2.2T+O(1).
\]
Solving in this order yields
\begin{equation}\label{gain6}
 S=1.2\tau-.32T+O(1),\qquad \tau=25.2T+O(1).
\end{equation}
The deficit $.32T$ in $S$ lengthens the recovery of $y$ by
$3.2T$ relative to the calculation with $s$ fixed at $1.2$.
At the hit $y=.05$ we obtain
\begin{align*}
 \log w&=\tau-2S+O(1)=-34.64T+O(1),\\
 \log z&=-T+\tau-2S+O(1)=-35.64T+O(1).
\end{align*}
In particular $10000\int_0^\tau y\dd t$ contributes only to the
bounded error.

\subsection{Return to the section and the limiting communities}

\lead{The last increase of $z$}
Continue until $z=.01$ or $s=1.19$, whichever occurs first.
While $s\ge1.19$, the inequality $y\ge.05$ persists and
$f_6\le1-2(1.19)+.31<0$. Thus $w$ decreases from an exponentially
small value, $f_5\ge497$ for large $T$, and
\[
 \int z\dd t\le.01/497,\qquad \int w\dd t=o(1).
\]
From \eqref{norm}, $\log R$ can decrease by at most
$.8\int w\dd t$, so $R=1-o(1)$ throughout.

If $s$ reached $1.19$ first, consider the interval from its last
crossing of $1.195$ until this hit. On that interval
$1-s+se_2/2\ge0$ for large $T$, since $e_2=1/3-o(1)$ and
$s\le1.195$. By \eqref{stot} the logarithmic loss of $s$ could
be at most $2(.01/497)+o(1)$, less than $\log(1.195/1.19)$.
Hence $z$ reaches $.01$ first. This passage has a finite duration
$\ell$ tending to infinity with $T$, since $z$ starts exponentially
small and $f_5$ is bounded above. The inequality
$\dot y\ge y(.09-y)$ gives $y\ge.08$ at exit, and the estimates
for $s,R$ give $x_i\ge.2$ there. Thus we have returned to
\eqref{sect}.

\lead{The return coefficient}
Already the decrease of $w$ on the last passage gives
$T_{\rm next}\ge(34.64/32)T-O(1)=(433/400)T-O(1)$.
We can determine its further decrease using the same two
identities as in \eqref{gain6}. Both $\log(x_1x_2x_3)$ and
$\log y$ have bounded changes over this passage. Since
$\int(z+w)\dd t=O(1)$, first \eqref{logs} and then the equation
for $y$ yield
\[
 \int s\dd t=1.2\ell+O(1),\qquad
 \int y\dd t=.1\ell+O(1).
\]
Integrating the last two rates in \eqref{lv} now gives
\[
 35.64T=998.6\ell+O(1),\qquad
 32T_{\rm next}=34.64T+1.4\ell+O(1).
\]
It follows that
\[
 T_{\rm next}
 =\frac1{32}\left(34.64+\frac{1.4\cdot35.64}{998.6}\right)T+O(1)
 =\frac{173207}{159776}T+O(1).
\]
For all sufficiently large $T$ we can iterate with
$T_{\rm next}\ge1.04T$. The return times diverge and
$w=e^{-32T}$ tends to zero along these crossings, proving
Proposition~\ref{tlv}.\qed

\lead{The two components visited by one orbit}
The entire $\omega$-limit set lies on the extinction boundary.
In the first passage the estimate $\int_0^t z\dd v=t+O(1)$ holds
for every initial subinterval, since $z$ is bounded above and
away from zero throughout. Thus $\log w=-32T+32t+O(1)$ up to
time $T/2$, and $y$ is exponentially small from then through
the second passage. During recovery $y$ stays exponentially small
up to time $15T$, after which $w$ remains exponentially small
until the next section.

At recovery time $\sqrt T$ the bounded rates and \eqref{pass2}
still give $x_2,x_3\to0$, while $w,z\to0$ and $x_1\to1$ by
logistic comparison. At recovery time $15T$ we have
$x_i\to.4$ for all three base species and $y,z,w\to0$. Thus
the same limit set contains the equilibrium at label $1$ in the
terminal triangle and the equilibrium at label $123$ in a
different component.

The passage between these communities is already present in
$y=z=w=0$. In time $\dd\sigma=s\dd t$ the base frequencies evolve
autonomously on the triangle and the mass equation becomes
\[
 \frac{\dd s}{\dd\sigma}=1-(1-e_2/2)s .
\]
For an unequal positive frequency triple at time zero, follow its
complete frequency orbit and choose the bounded solution
\[
 s(\sigma)=\int_{-\infty}^\sigma
 \exp\left(-\int_v^\sigma (1-e_2(a)/2)\dd a\right)\dd v .
\]
It lies in $[1,1.2]$. By \eqref{norm}, $R$ increases strictly
from zero to one, since any limit set at a positive value of $R$
must be the center. Hence the backward limit set lies on the
boundary triangle and the forward limit is the $123$ equilibrium.
The graph has no edge out of the singleton triangle. The term
$-.32T$ in \eqref{gain6} measures how the time spent recovering
from that triangle affects the next return.

\section{Exact calculations for the examples}\label{checks}

For a label $S$ let $r(S)$ be the population rate vector in the
corresponding table, including the change of time when necessary.
For the systems listed below the label determines this vector uniquely.
For the weights specified in the text define
\[
 m=\min_C\,\min_{S\in C} w^C\cdot r(S).
\]
The weights are unnormalized, so the size of $m$ depends on the
representatives chosen. The counts exclude the full community
and include the origin.
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lrrrr@{}}
\toprule
System & Labels & Edges & SCCs & $m$\\
\midrule
Five competitors, \eqref{mat} & 12 & 36 & 4 & $47/200$\\
Smooth system, \eqref{four} & 9 & 15 & 3 & $187/250$\\
Polynomial pair, \eqref{field} (each) & 10 & 18 & 6 & $1$\\
Open family at its center, \eqref{openmat} & 11 & 29 & 4 & $7/850$\\
Six-species affine system, \eqref{lv} & 13 & 38 & 4 & $9/1250$\\
\bottomrule
\end{tabular}
\end{center}

The supplementary file \texttt{anc/verify\_permanence.py} uses Python~3
and SymPy. Run it without optimization from its directory with
\begin{center}
\texttt{python3 verify\_permanence.py}
\end{center}
For the three affine systems the calculation solves the resident
equations on each candidate support. For the smooth example and the polynomial pair
it uses the boundary classifications in Sections~\ref{fourbound}
and \ref{polybound}. In each case it applies \eqref{edge} to ordered
pairs, finds the classes of mutual reachability, and evaluates the
weights on all labels in each class.

The script checks the splitting endpoints and instances of
\eqref{copydet}, the transverse linearization along the first connection,
the coefficients in the return estimates and in
\eqref{physicalaverage}, the adjoint recurrence
at its first step, and the vertex inequalities of
Lemma~\ref{lem:cone}. For the nonlinear examples it checks the
planar product identities, the two projected equations, the common
rate table, the mixture \eqref{mixture}, the extinction bounds and
the arithmetic of \eqref{cornertimes} and \eqref{exactext}.
The classification of recurrent states,
the iteration of the return maps and the isolation in
\eqref{isolate} are proved in the text. The approximation in
\sect{polythreshold} is an existence argument and uses no
prescribed polynomial degree.

\clearpage
\phantomsection

\end{document}